\pdfoutput=1
\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=6pt]{caption}
\usepackage{array}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,urlcolor=blue!55!black,citecolor=blue!55!black,linkcolor=blue!55!black]{hyperref}
\definecolor{pqInk}{RGB}{32,53,78}
\definecolor{pqBlue}{RGB}{192,224,244}
\definecolor{pqTeal}{RGB}{32,118,111}
\definecolor{pqAmber}{RGB}{149,67,17}
\hypersetup{
  pdftitle={The Density of Peaceable Queens Is 7/48},
  pdfauthor={Jason Davies},
  pdfsubject={Extremal combinatorics and computer-assisted proof}
}

\setlist{itemsep=2pt,parsep=0pt,topsep=5pt}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\PP}{\Pr}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\fl}[1]{\lfloor #1 \rfloor}
\newcommand{\ce}[1]{\lceil #1 \rceil}
\newcommand{\maj}{\operatorname{maj}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\TT}{\mathbb{T}}

\title{\textbf{The Density of Peaceable Queens Is $7/48$}}
\author{Jason Davies\thanks{\href{mailto:jason@jasondavies.com}{\texttt{jason@jasondavies.com}}}}
\date{16 December 2026}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE \@title\par}\vspace{.65em}
    \ifx\@author\@empty\else{\large\@author\par}\medskip\fi
    {\large \@date\par}
  \end{center}\vspace{.4em}}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
Let $a(n)$ be the largest $m$ for which $m$ white and $m$ black queens fit on an $n\times n$ board with no attacks between colours. We prove
\[ a(12k)=21k^2\quad(k\ge1),\qquad \lim_{n\to\infty}a(n)/n^2=7/48. \]
On every board of side $12k$ both colours attack every vacant square at optimality. For $k\ge8{,}600$ there are exactly $32$ labelled optima. In a continuum model with fractional line colours and independent Haar labels in any compact abelian group, the eight Ainley orientations give the only extremal axes. Quantitative stability gives convergence in area to this family on growing near-optimal boards. The proof combines local sampling, weighted optimization over both diagonal families and exact finite certificates. Lean~4.37.0 checks the algebraic reductions.
\end{abstract}
\noindent\textbf{AI transparency statement.} AI systems developed the proof, certificates, Lean formalization and manuscript under the author's direction. See the declaration at the end.
\section{Introduction}\label{sec:intro}

Ainley's construction~\cite[Fig.~28(A)]{Ainley1977} places $\frac{7}{48}n^2+O(n)$ queens of each colour on an $n\times n$ board. One colour takes the first half of the rows and the first and third quarters of the columns. The other takes the complementary rows and columns (Figure~\ref{fig:ainley}). We prove that this density is optimal. For $n=12k$, neither army can exceed $21k^2$ while the other retains $21k^2$ queens.
\par
% The coordinates are (column,row), both in twelfths, with rows increasing down.
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=4.9mm,y=-4.9mm,font=\footnotesize,
  edge/.style={draw=pqInk,line width=.48pt,line join=round},
  crown/.pic={
    \path[draw=pqInk,fill=#1,line width=.43pt,line join=round]
      (-.255,.125) -- (-.385,-.196) -- (-.202,-.067) --
      (-.190,-.307) -- (-.073,-.112) -- (0,-.38) --
      (.073,-.112) -- (.190,-.307) -- (.202,-.067) --
      (.385,-.196) -- (.255,.125)
      .. controls (.205,.221) and (.257,.254) .. (.302,.308)
      -- (.332,.373) -- (-.332,.373) -- (-.302,.308)
      .. controls (-.257,.254) and (-.205,.221) .. cycle;
    \foreach \u/\v in {-.385/-.196,-.19/-.307,0/-.38,.19/-.307,.385/-.196}
      \fill[pqInk] (\u,\v) circle[radius=.048];
  }]
  % Colour bands are identical in the two pictures.
  \foreach \dx in {0,15.4}{
    \begin{scope}[shift={(\dx,0)}]
      \fill[white] (0,-.53) rectangle (12,-.20);
      \fill[pqInk] (3,-.53) rectangle (6,-.20) (9,-.53) rectangle (12,-.20);
      \draw[edge] (0,-.53) rectangle (12,-.20);
      \fill[white] (-.53,0) rectangle (-.20,12);
      \fill[pqInk] (-.53,6) rectangle (-.20,12);
      \draw[edge] (-.53,0) rectangle (-.20,12);
    \end{scope}
  }
  % Agreement sets of (63,455,4095,61688) with k=1.
  \fill[pqBlue!21] (0,0) rectangle (12,12);
  \foreach \i in {0,...,11} {
    \foreach \j in {0,...,5}{
      \pgfmathtruncatemacro{\start}{2*\j+mod(1+\i,2)}
      \fill[pqBlue] (\start,\i) rectangle ++(1,1);
    }
  }
  \draw[step=1,pqInk!27,line width=.17pt] (0,0) grid (12,12);
  \draw[edge] (0,0) rectangle (12,12);
  \foreach \i/\j in {0/0,0/6,0/7,0/8,1/0,1/1,1/6,1/7,1/8,
    2/0,2/1,2/2,2/7,2/8,3/0,3/1,3/2,3/8,4/1,4/2,5/2}{
    \pic at (\j+.5,\i+.5) {crown=white};
    \draw[pqInk,line width=.38pt] (\j+.245,\i+.642) -- ++(.51,0);
  }
  \foreach \i/\j in {6/9,6/10,7/9,7/10,7/11,8/4,8/9,8/10,8/11,
    9/3,9/4,9/5,9/10,9/11,10/3,10/4,10/5,10/11,11/3,11/4,11/5}{
    \pic at (\j+.5,\i+.5) {crown=pqInk};
    \draw[white,line width=.38pt] (\j+.269,\i+.642) -- ++(.462,0);
  }
  \node at (6,12.84) {\textbf{(a)} $21$ queens of each colour};
  \begin{scope}[shift={(15.4,0)}]
    \fill[pqBlue!36] (0,0) rectangle (12,12);
    \foreach \j in {3,6,9} \draw[densely dashed,pqInk!60,thin] (\j,0) -- (\j,12);
    \draw[densely dashed,pqInk!60,thin] (0,6) -- (12,6);
    \foreach \j/\t in {3/{\frac14},6/{\frac12},9/{\frac34}}
      \node[above,inner sep=2pt] at (\j,-.53) {$\t$};
    \node[left] at (-.53,6) {$\frac12$};
    \path[edge,fill=white] (0,0)--(3,3)--(3,6)--(2,6)--(0,4)--cycle;
    \path[edge,fill=white] (6,0)--(9,0)--(9,3)--(8,4)--(6,2)--cycle;
    \path[edge,fill=pqInk] (12,12)--(9,9)--(9,6)--(10,6)--(12,8)--cycle;
    \path[edge,fill=pqInk] (6,12)--(3,12)--(3,9)--(4,8)--(6,10)--cycle;
    \draw[edge] (0,0) rectangle (12,12);
    \node[font=\small] at (1.48,3.47) {$\dfrac{23}{288}$};
    \node[font=\small] at (7.52,1.55) {$\dfrac{19}{288}$};
    \node at (6,12.84) {\textbf{(b)} Area $\frac{23}{288}+\frac{19}{288}=\frac7{48}$ per colour};
  \end{scope}
\end{tikzpicture}
\caption{Ainley's construction on the $12\times12$ board and the unit square. The bands give the row and column colours. In the continuum the two black pentagons are half-turn images of the white ones.}
\label{fig:ainley}
\end{figure}
Call the armies \emph{peaceable} if no white queen attacks a black queen along a row, column, sum diagonal or difference diagonal. Write $a(n)$ for the maximum of the smaller army size, equivalently the largest common size. Each occupied line is monochromatic. A \emph{completion} assigns that colour to the line and colours empty lines arbitrarily. A cell is an \emph{agreement} if its four lines have the same colour. Every queen occupies an agreement, and we may fill all agreements simultaneously (Lemma~\ref{lem:completion}).
\subsection{Finite boards}\label{subsec:main-results}

Call $k$ the \emph{stride} on a board of side $12k$. Write $x_+=\max(x,0)$ and let $\ind_E$ denote the indicator of $E$. The \emph{Ainley axes} are the row and column colourings just described, with their reflections and transposes. We count placements with board coordinates and colours labelled.
\begin{theorem}[Exact count and limiting density]\label{thm:exact-12k}
For every integer $k\ge1$,
\begin{equation}\label{eq:exact-12k}
  a(12k) = 21k^2.
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Saturation)} If a peaceable placement on a $12k\times 12k$ board has at least $21k^2$ queens of each colour, then each army has size exactly $21k^2$, every agreement in every consistent line completion is occupied, and every vacant cell is attacked by queens of both colours.
  \item \textup{(All-$n$ bounds and limit)} For every integer $n \ge 1$,
  \begin{equation}\label{eq:all-n-sandwich}
    21\fl{n/12}^2 \;\le\; a(n) \;\le\; 21\ce{n/12}^2 - \ind_{12\nmid n},
  \end{equation}
  and in particular $7(n-11)_+^2 \le 48a(n) \le 7(n+11)^2$ and $\lim_{n\to\infty} a(n)/n^2 = 7/48$.
  \item \textup{(Balance and classification)} Each army in an optimal placement occupies more than $11k/2$ rows and more than $11k/2$ columns. In every consistent completion the white row and column counts $R_0,C_0$ satisfy
  \[
   j:=\max\{|12k-R_0-C_0|,|R_0-C_0|\}\le45,\qquad j\le32\ \text{if $j$ is even}.
  \]
  For $k\ge240$ we have $j\le33$ and the total number of vacant rows and columns is at most two. For $k\ge8{,}600$ there are precisely $32$ labelled optimal placements, all with Ainley axes.
\end{enumerate}
\end{theorem}
By saturation the gap between OEIS~A308632 and A250000 is zero at every multiple of twelve~\cite{OEIS_A250000,OEIS_A308632}.
\subsection{Background and independent work}
Bosch~\cite{Bosch1999,Bosch2000} formulated the problem as an integer programme. Petrie~\cite{Petrie2002} and Smith, Petrie and Gent~\cite{SmithPetrieGent2004} studied symmetry breaking. DiMichele and Forbes~\cite{DiMicheleForbes2026} discuss the problem as a teaching example. OEIS~A250000 records computations by Pratt, Tabatabai and others~\cite{OEIS_A250000}. Jubin rediscovered Ainley's construction in 2015~\cite{OEIS_A250000,Sloane2018}. Yao and Zeilberger~\cite{YaoZeilberger2022} studied its optimality within a family of pentagonal regions and conjectured optimality in general.

Van Bommel and MacEachern~\cite{vanBommelMacEachern2018} proved $a(n)\le n^2/4$. Clinch, Drescher, Huynh and Saffidine~\cite{CDHS2025} improved this to $0.1716n^2$ for all sufficiently large $n$. For the toroidal analogue $t(n)$ they proved $t(n)\le n^2/8$ for odd $n$ and $t(n)\ge0.1339n^2$ for sufficiently large even $n$. Harries's exact parity formula~\cite{Harries2026} gives
$\lim_{h\to\infty}t(2h)/(2h)^2=1-\sqrt3/2\approx0.13397<7/48$.
The boundary of the ordinary board thus matters even in the limit.

The exact value $a(49)=349<350$~\cite{Davies2026Shortfall} rules out the conjectural formula $\fl{7n^2/48}$ for general $n$.

We warmly acknowledge Anton Nazarov's simultaneous, independent Lean~4 proof of the limiting density, via the subsequence $n=12k$ with $k$ odd (release \texttt{v1.0.0}, 15~December 2026)~\cite{Nazarov2026}. Our direct argument on $12k$ boards and compact abelian groups gives the exact count and saturation at every stride, continuum uniqueness, quantitative stability and the classification of the $32$ optima for large strides.
\subsection{A common price for the two colours}
Put $A=7/48$. Call the row and column families the \emph{axes} and each family of parallel diagonals a \emph{pencil}. In the continuum, sample $(x,a)$ and $(y,b)$ independently from the product of Lebesgue measure on $[0,1]$ and normalized Haar measure on a compact abelian group $G$. The trivial group gives the ordinary square. All line colourings are product-measurable with values in $[0,1]$, where $1$ denotes white. The axes $R,C$ have domain $[0,1]\times G$ and the pencils $S,D$ have domains $[0,2]\times G$ and $[-1,1]\times G$. The agreement densities are
\begin{align}
  W &= \EE\big[R(x,a)\,C(y,b)\,S(x+y,a+b)\,D(x-y,a-b)\big], \label{eq:W-def}\\
  B &= \EE\big[(1-R(x,a))(1-C(y,b))(1-S(x+y,a+b))(1-D(x-y,a-b))\big]. \label{eq:B-def}
\end{align}
Fix the axes. Give white agreements price $p\in[0,1]$ and black agreements price $1-p$ throughout. With $H_p=pW+(1-p)B$, put
\begin{equation}\label{eq:VG-UG-def}
  V_G(p) := \sup_{S,D}\big\{pW + (1-p)B\big\}, \qquad U_G := \inf_{0 \le p \le 1} V_G(p).
\end{equation}
A \emph{mixture} draws a pencil pair independently of the cell and averages its scores. For every pair or mixture, $\min(W,B)\le U_G$, with equality for some mixture with $W=B$ (Proposition~\ref{prop:nested}). For trivial $G$, let $U_{\mathrm{pur}}$ be the supremum of the smaller mean score over mixtures obtained by thresholding two fractional pencils at a common uniform level.

On boards write $W_0=n^2W,B_0=n^2B$ for agreement counts, $V_n,U_n$ for the analogous binary optima and $U_{\mathrm{cnt}}=n^2U_n$. We omit subscripts on $V,U$ when clear.
\subsection{Reference patterns and stability}\label{subsec:ainley-ref}
For $u=\EE R$, $v=\EE C$ put
\begin{equation}\label{eq:mean-coords}
  z=96|1-u-v|,\quad d=96|u-v|,\quad r=z+d,\quad c=z-d,\quad M=\max(z,d).
\end{equation}
Exchanging colours (sending $p$ to $1-p$) and transposing if necessary gives $u\le v$ and $u+v\le1$. Then $192u=96-r$ and $192v=96-c$. In any orientation
\[ r=192\max(|u-\tfrac12|,|v-\tfrac12|),\qquad M=96(|u-\tfrac12|+|v-\tfrac12|). \]
Thus the feasible triangle $\mathcal T=\{z,d\ge0,\ z+d\le96\}$ has area $4608$. Equivalently $0\le r\le96$ and $-r\le c\le r$.
\begin{definition}[Ainley orientations and distances]\label{def:ainley}
Number bits from zero, least significant first. Bit $i$ of an axis word colours $[i/12,(i+1)/12)$ independently of the label, or the $k$ lines starting at $ik$ on the grid. We use the transpose of the opening example as reference. Its masks $(455,63)=(\mathtt{000111000111},\mathtt{000000111111})_2$ give white rows in $[0,1/4)\cup[1/2,3/4)$ and white columns in $[0,1/2)$. Independent reflections and transposition give eight labelled orientations, including the colour complements. Negate the label on a reflected axis.

Let $X=D_*$ be the least total $L^1$ distance of the axes to these pairs. Each grid line has weight $1/(12k)$. Distinct orientations are at least one apart, and distances to complementary pairs sum to two, so $X\le1$. Transform the whole configuration to make a closest pair $(455,63)$. The reference pencils have white sets
\[ S^0:\ s\in[0,1),\qquad D^0:\ \rho\in[-1/3,0)\cup[1/3,3/4). \]
These are $24$-bit masks $\mathtt{0xfff}$ and $\mathtt{0x1f0f00}$ of slot width $1/12$ and origins $0,-1$, respectively. On the grid use $s=(i+j)/(12k)$ and $\rho=(i-j)/(12k)$ with indices starting at zero. Let $Y$ be the total $L^1$ distance to these pencils on all sum slots and difference slots $3$ through $20$, i.e., $[-3/4,3/4)$. Use length times Haar measure or the same grid weights as for $X$, and take the mean for mixtures. The six omitted slots have no cell with agreeing reference axes.

For an axis $f$, let $N_f(x,a)=\sum_{i=0}^{11}f((i+x)/12,a)$ with independent uniform offset $x$ and Haar label $a$. On the grid sum over a uniform residue class modulo $k$. Define the population dispersions
\begin{equation}\label{eq:dispersion-def}
 a_f=\EE|N_f-6|,\qquad P=a_R+a_C .
\end{equation}
Each reference word has six ones at every offset, so $P\le12$ and $P\le12X$.
\end{definition}
The continuous Ainley patterns fill all reference agreements and leave every other point vacant. The ordinary continuum density is the supremum of $\min(W,B)$ for binary lines on the unlabelled square.
\begin{theorem}[Continuum upper bound and uniqueness of extremizers]\label{thm:continuum-unique}
For every compact abelian group $G$, including the trivial group, and all product-measurable $R,C:[0,1]\times G\to[0,1]$,
\begin{equation}\label{eq:UG-bound}
  U_G \;\le\; \frac{7}{48},
\end{equation}
with $U_G=7/48$ precisely for the eight labelled Ainley axis pairs up to null sets. At equality, orient the axes as $(455,63)$. The unique minimizing price is $1/2$, and every maximizer of $H_{1/2}$ agrees almost everywhere with $S^0,D^0$ on $[0,2]\times G$ and $[-3/4,3/4)\times G$, respectively. The ordinary continuum density and the supremum of $U_{\mathrm{pur}}$ both equal $7/48$.
\end{theorem}
\begin{theorem}[Quantitative global stability in the continuum]\label{thm:continuum-stability}
For $G,R,C$ as in Theorem~\ref{thm:continuum-unique}, put $\Delta=A-U_G$ or, for a given configuration or mixture, $\Delta=A-\min(W,B)$. With~\eqref{eq:mean-coords} and Definition~\ref{def:ainley},
\begin{equation}\label{eq:global-continuum}
  \Delta \;\ge\; \max\left\{
    \min\!\left(\frac{M^2}{47{,}185{,}920},\; \frac{1}{9{,}216{,}000{,}000}\right),\;
    \frac{X^2}{9{,}216{,}000{,}000},\;
    \frac{P^2}{1{,}327{,}104{,}000{,}000}
  \right\}.
\end{equation}
Furthermore, whenever
\begin{equation}\label{eq:ball-threshold}
  \Delta \;\le\; \frac{1}{45{,}158{,}400{,}000},
\end{equation}
the closest Ainley orientation is unique, and
\begin{equation}\label{eq:ball-stability}
  X \;\le\; \frac{1}{5000}, \qquad X^2 \;\le\; 1500\Delta, \qquad X + Y \;\le\; 2608\sqrt{\Delta},
\end{equation}
where for $\Delta=A-U_G$ we use an equalizing mixture with $W=B=U_G$. For this deficit in the range~\eqref{eq:ball-threshold}, every minimizing price $p$ and every pair maximizing at $p$, even outside the mixture, satisfy
\begin{equation}\label{eq:price-support-loc}
  \left|p - \frac{1}{2}\right| \;\le\; 181\sqrt{\Delta}, \qquad Y \;\le\; 7285\sqrt{\Delta}.
\end{equation}
\end{theorem}
\pagebreak[3]
\begin{theorem}[Unrestricted finite stability and occupied-set convergence]\label{thm:finite-stability}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item On a board of side $12k$ ($k\ge1$), fix any consistent completion. Let $\tau=1/k$ and let $s\le A$ be the smaller agreement fraction or the smaller army fraction. Put $\Delta := A - s$ and $L := \Delta + 275\tau^2/92{,}160$. Then
\begin{equation}\label{eq:global-finite}
    L \;\ge\;\max\left\{
       \min\!\left(\frac{M^2}{47{,}185{,}920},\; \frac{1}{9{,}216{,}000{,}000}\right),\;
       \frac{X^2}{9{,}216{,}000{,}000},\;
       \frac{P^2}{1{,}327{,}104{,}000{,}000}
    \right\}.
  \end{equation}
  If $L \le 1/45{,}158{,}400{,}000$, the closest orientation is unique and
  \begin{equation}\label{eq:local-finite}
    X \;\le\; \frac{1}{5000}, \qquad X^2 \;\le\; 1500L, \qquad X + Y \;\le\; 2608\sqrt{L} + 7\tau,
  \end{equation}
  and every minimizing price $p$ and maximizing pencil pair at $p$ satisfy $|p-1/2| \le 181\sqrt{L} + 7\tau/40$ and $Y \le 7285\sqrt{L} + 51\tau/4$.
  \item On any $n\times n$ board ($n\ge1$) suppose both peaceable armies have size at least $(A-\delta)n^2$, $\delta\ge0$. Represent each cell by a square of side $1/n$ in $[0,1]^2$. Let $E_n\in[0,1]$ be the least area of three-state disagreement (white, black or vacant) with the eight continuous Ainley patterns. Let $N=12\ce{n/12}$ and put
  \[
    s_0^2=\delta+A\big(1-n^2/N^2\big)+\frac{55}{128N^2}\le\delta+\frac4n,\qquad s_0\ge0.
  \]
  Then
  \begin{align}
    E_n &\;\le\; 2s_0^2 + 5216s_0 + \frac{358}{N} &&\text{if } s_0^2 \le \frac{1}{45{,}158{,}400{,}000}, \label{eq:En-local}\\
    E_n &\;\le\; \min(1,\, 213{,}000\,s_0) &&\text{always}. \label{eq:En-global}
  \end{align}
  Hence $E_n\to0$ whenever $n\to\infty$ and $\delta\to0$.
\end{enumerate}
\end{theorem}
\begin{remark}[Order of optimization]
The common price may depend on the axes. Theorem~\ref{thm:continuum-unique} leaves open the bound at the prescribed rook price $p_0=(1-u)(1-v)/(uv+(1-u)(1-v))$ when defined. Even in the odd-stride wedge of Figure~\ref{fig:atlas}, we fix the price before maximizing over the pencils. Only the choice of auxiliary inequality depends on the pencil assignment (Proposition~\ref{prop:odd-exterior}).
\end{remark}
\begin{figure}[!tb]
\centering
\begin{tikzpicture}[>=Stealth]
  \definecolor{colAnalytic}{RGB}{224,231,241}
  \definecolor{colMoment}{RGB}{231,222,243}
  \definecolor{colExtAxis}{RGB}{192,224,244}
  \definecolor{colZeroPolar}{RGB}{184,232,220}
  \definecolor{colParityWedge}{RGB}{248,174,114}
  \definecolor{colIntBg}{RGB}{252,247,232}
  \definecolor{colOMS}{RGB}{226,198,174}
  \definecolor{colIMS}{RGB}{216,195,232}
  \definecolor{colOpp}{RGB}{238,194,218}
  \definecolor{colClass}{RGB}{244,196,196}
  \definecolor{colUR}{RGB}{204,175,216}
  \definecolor{colIR}{RGB}{214,235,178}
  \definecolor{colSB}{RGB}{252,240,164}
  \definecolor{colCP}{RGB}{250,206,158}
  \definecolor{colFO}{RGB}{186,214,244}
  \definecolor{colFS}{RGB}{172,226,238}
  \definecolor{colSS}{RGB}{164,224,210}
  \definecolor{colWMT}{RGB}{182,232,188}

  % Full triangle, with the parity-dependent part drawn last.
  \begin{scope}[scale=0.068]
    \fill[colAnalytic] (23,0) -- (96,0) -- (23,73) -- cycle;
    \fill[colMoment] (0,31) -- (23,31) -- (23,73) -- (0,96) -- cycle;
    \fill[colExtAxis] (0,20) -- (10,10) -- (12,8) -- (14,10) -- (12,12)
                      -- (16,16) -- (23,9) -- (23,31) -- (0,31) -- cycle;
    \fill[colZeroPolar] (10,0) -- (16,0) -- (13,3) -- (17,7) -- (20,4)
                        -- (23,7) -- (23,9) -- (16,16) -- (12,12) -- (14,10)
                        -- (12,8) -- (10,10) -- cycle;
    \fill[colParityWedge] (16,0) -- (23,0) -- (23,7) -- (20,4) -- (17,7) -- (13,3) -- cycle;
    \fill[colIntBg] (0,0) -- (10,0) -- (10,10) -- (0,20) -- cycle;

    \draw[thin,black!55] (23,0) -- (23,73);
    \draw[thin,black!55] (0,31) -- (23,31);
    \draw[thin,black!50] (10,10) -- (12,8) -- (14,10) -- (12,12) -- (16,16) -- (23,9);
    \draw[thin,black!50] (10,6) -- (13,3);

    \draw[thin,black!75] (16,0) -- (23,0) -- (23,7) -- (20,4) -- (17,7) -- (13,3) -- cycle;

    \draw[thick,black] (0,0) -- (96,0) -- (0,96) -- cycle;
    \draw[very thick,blue!45!black] (0,0) -- (10,0) -- (10,10) -- (0,20) -- cycle;

    \node[font=\tiny\bfseries,text=blue!45!black] at (4.4,6.4) {(b)};

    \fill[red!75!black] ({68/3},0) circle (1.35);

    \draw[->] (0,0) -- (103,0) node[right,font=\small] {$z$};
    \draw[->] (0,0) -- (0,103) node[above,font=\small] {$d$};
    \foreach \x in {0,23,48,72,96} {
      \draw (\x,1.5) -- (\x,-1.5) node[below,font=\scriptsize] {$\x$};
    }
    \foreach \y in {20,31,48,72,96} {
      \draw (1.5,\y) -- (-1.5,\y) node[left,font=\scriptsize] {$\y$};
    }

    \node[font=\scriptsize,align=center,text=black!85] at (55,12.5)
      {\textbf{Analytic white}\\[-1pt]\textbf{ceiling} ($z \ge 23$)\\[-1pt]area $2{,}664.5$};
    \node[font=\footnotesize,align=center,text=black!85] at (11.5,53)
      {\textbf{Moment}\\[-1pt]\textbf{cover}\\$d \ge 31$\\[-1pt]{\scriptsize ($1{,}230.5$)}};

    \draw[->,thin,black!65] (41,85) -- (13.5,24.5);
    \node[font=\scriptsize,align=left,anchor=west,inner sep=1pt] at (41.5,86)
      {\textbf{All strides}\\[-1pt]C, D, F, G, R, O};

    \draw[->,thin,teal!70!black] (54,68) -- (17.5,11.5);
    \node[font=\scriptsize,align=left,anchor=west,inner sep=1pt] at (54.5,69)
      {\textbf{Zero-charge panels}\\[-1pt]{\scriptsize \textbf{A, B, K, W, N} (all strides)}};

    \draw[->,thin,orange!75!black] (64,49) -- (20.4,3.0);
    \node[font=\scriptsize,align=left,anchor=west,draw=orange!65!black,very thin,fill=orange!8,inner sep=2pt] at (64.5,48)
      {\textbf{Parity wedge} ($48.5$)\\[-1pt]Odd $k$ uses $S\!\perp\!D$\\[-1pt]Otherwise, half-shifts};

    \draw[->,thin,red!75!black] (35,-10.5) -- (23.2,-1.3);
    \node[font=\scriptsize,anchor=west,text=red!70!black] at (35.5,-10.5)
      {$\frac{3025}{144}$ obstruction at $(\frac{68}{3},0)$};

    \node[font=\footnotesize] at (48,-19.5) {\textbf{(a)} The mean triangle $\mathcal{T}$ (area $4{,}608$)};
  \end{scope}

  % Interior. A later strip takes precedence over the rectangles beneath it.
  \begin{scope}[shift={(9.1,0)},scale=0.341]
    \fill[colZeroPolar!35] (0,0) rectangle (12.0,20.8);
    \fill[colExtAxis!45] (0,20) -- (10,10) -- (12.0,8.0) -- (12.0,20.8) -- (0,20.8) -- cycle;

    \fill[colUR]    (8,0) rectangle (10,6);
    \fill[colIR]    (6,0) rectangle (8,2);
    \fill[colSB]    (5,0) rectangle (6,1.5);
    \fill[colCP]    (4,2) -- (4.5,1.5) -- (6,1.5) -- (6,2) -- (4,4) -- cycle;

    \fill[colFO]    (0,0) -- (4,4) -- (0,8) -- cycle;
    \fill[colFS]    (0,0) -- (4,2) -- (4,4) -- cycle;
    \fill[colSS]    (0,0) -- (5,1.25) -- (5,1.5) -- (4.5,1.5) -- (4,2) -- cycle;
    \fill[colWMT]   (0,0) -- (5,0) -- (5,1.25) -- cycle;

    \fill[colClass] (0,8) -- (7,1) -- (8,2) -- (0,10) -- cycle;
    \fill[colOpp]   (0,10) -- (8,2) -- (9,3) -- (0,12) -- cycle;
    \fill[colIMS]   (0,12) -- (8,4) -- (10,6) -- (0,16) -- cycle;
    \fill[colOMS]   (0,16) -- (10,6) -- (10,10) -- (0,20) -- cycle;

    \draw[thin,black!70] (0,16) -- (10,6);
    \draw[thin,black!70] (0,12) -- (9,3);
    \draw[thin,black!70] (0,10) -- (8,2);
    \draw[thin,black!70] (0,8) -- (7,1);
    \draw[thin,black!70] (8,0) -- (8,2);
    \draw[thin,black!70] (6,0) -- (6,2) -- (7,1);
    \draw[thin,black!70] (5,0) -- (5,1.5);
    \draw[thin,black!70] (4,2) -- (4,4);
    \draw[thin,black!70] (0,0) -- (4,4);
    \draw[thin,black!70] (0,0) -- (4,2) -- (4.5,1.5) -- (6,1.5);
    \draw[thin,black!70] (0,0) -- (5,1.25);
    \draw[thin,black!70] (12,8) -- (10,10);
    \draw[thin,black!70] (7,1) -- (8,2);
    \draw[thin,black!70] (8,2) -- (9,3);
    \draw[thin,black!70] (8,4) -- (10,6);

    \draw[very thick,blue!45!black] (0,0) -- (10,0) -- (10,10) -- (0,20) -- cycle;

    \fill[red!75!black] (0,0) circle (0.30);

    \draw[->] (0,0) -- (12.8,0) node[right,font=\small] {$z$};
    \draw[->] (0,0) -- (0,21.8) node[above,font=\small] {$d$};
    \foreach \x in {0,2,4,6,8,10} {
      \draw (\x,0.25) -- (\x,-0.25) node[below,font=\scriptsize] {$\x$};
    }
    \foreach \y in {4,8,12,16,20} {
      \draw (0.25,\y) -- (-0.25,\y) node[left,font=\scriptsize] {$\y$};
    }

    \node[font=\scriptsize,rotate=-45] at (4.6,13.4) {\textbf{Outer strip} ($40$)};
    \node[font=\scriptsize,rotate=-45] at (4.0,10.0) {\textbf{Inner strip} ($36$)};
    \node[font=\scriptsize,rotate=-45] at (3.2,7.8)  {\textbf{Opp.} ($17$)};
    \node[font=\scriptsize,rotate=-45] at (2.7,6.3)  {\textbf{Class.} ($15$)};
    \node[font=\scriptsize] at (9.04,1.54) {\textbf{UR}};
    \node[font=\scriptsize] at (7.0,0.67) {\textbf{IR}};
    \node[font=\tiny,rotate=90] at (5.5,0.75) {\textbf{SB}};
    \node[font=\scriptsize,align=center] at (1.55,4.15) {\textbf{FO}\\[-1pt]{\tiny ($16$)}};
    \node[font=\scriptsize] at (3.13,2.35) {\textbf{FS}};
    \node[font=\scriptsize] at (3.7,1.38) {\textbf{S}};
    \node[font=\scriptsize] at (3.96,0.50) {\textbf{W}};

    \draw[->,thin,orange!75!black] (10.6,4.7) -- (4.65,2.45);
    \node[font=\scriptsize,anchor=west,inner sep=1pt] at (10.6,4.8) {\textbf{CP} ($\frac{23}{8}$)};

    \draw[->,thin,red!75!black] (1.2,-2.25) -- (0.18,-0.25);
    \node[font=\scriptsize,anchor=west,text=red!70!black] at (1.3,-2.3)
      {Balanced means ($z=d=0$)};

    \node[font=\scriptsize,align=center,text=black!70] at (8.65,17.3)
      {\textbf{Exterior}\\{\scriptsize $z \ge 10$ or $r \ge 20$}\\{\scriptsize (area $4{,}458$)}};

    \node[font=\footnotesize] at (6.0,-3.89) {\textbf{(b)} The $12$ interior regions (area $150$)};
  \end{scope}

  % Legend
  \begin{scope}[shift={(0.0,-2.05)},font=\scriptsize]
    \draw[black!25,rounded corners=2pt,fill=gray!4] (-0.3,-0.56) rectangle (14.9,0.26);
    \fill[colAnalytic,draw=black!45]   (0.0,-0.02) rectangle (0.32,0.12);
    \node[anchor=west] at (0.38,0.05)  {$z\ge 23$ (analytic)};
    \fill[colMoment,draw=black!45]     (2.85,-0.02) rectangle (3.17,0.12);
    \node[anchor=west] at (3.23,0.05)  {$d\ge 31$ (moment)};
    \fill[colExtAxis,draw=black!45]    (5.75,-0.02) rectangle (6.07,0.12);
    \node[anchor=west] at (6.13,0.05)  {All strides};
    \fill[colZeroPolar,draw=black!45]  (8.45,-0.02) rectangle (8.77,0.12);
    \node[anchor=west] at (8.83,0.05)  {Zero-charge \textbf{A,B,K,W,N}};
    \fill[colParityWedge,draw=black!45](12.50,-0.02) rectangle (12.82,0.12);
    \node[anchor=west] at (12.88,0.05) {Parity wedge};

    \fill[colWMT,draw=black!45]        (0.0,-0.40) rectangle (0.32,-0.26);
    \fill[colFO,draw=black!45]         (0.36,-0.40) rectangle (0.68,-0.26);
    \node[anchor=west] at (0.74,-0.33) {Central stability sectors (\textbf{W, S, FS, FO}, $b_{\max}\le 275$)};
    \fill[colOMS,draw=black!45]        (8.45,-0.40) rectangle (8.77,-0.26);
    \fill[colCP,draw=black!45]         (8.81,-0.40) rectangle (9.13,-0.26);
    \node[anchor=west] at (9.19,-0.33) {Strict exclusion ($8$ regions)};
  \end{scope}
\end{tikzpicture}
\caption{The mean triangle and its interior. In \textbf{(a)} the exterior has area $4{,}458$. Its parity wedge has area $48.5$ and contains the obstruction at $(68/3,0)$. Outside the wedge the proof is uniform in the stride, covering about $98.95\%$ of the full triangle. In \textbf{(b)} the regions are assigned in the order of Tables~\ref{tab:strict-sectors} and~\ref{tab:central-sectors}, which give the abbreviations and exact areas. The sector W includes the origin.}
\label{fig:atlas}
\end{figure}
\subsection{Proof strategy}\label{subsec:architecture}
The coordinates $z,d$ measure total colour imbalance and the discrepancy between axes. Even at $z=d=0$, neither axis need resemble an Ainley axis. Close to Ainley's pattern, moving its four cutoffs can preserve the score to first order. We need a quadratic loss that detects the positions of the lines.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{Pairing about the actual mean.}
Sample twelve equally spaced rows and twelve equally spaced columns. On each axis, pair observations whose populations straddle the mean. The weights of such a pair, or \emph{chord}, restore the original law and cancel linear terms in either pencil separately. An equalizing mixture lets us orient the axes before choosing a price (Sections~\ref{subsec:haar-duality} and~\ref{subsec:chords}).

\item \emph{Transfers between shared diagonals.}
Independence of each pencil from each axis alone allows a spurious gain. At $(z,d)=(68/3,0)$ a coupling gives expected counts $3025/144$ and $1513/72$, both above $21$ per sample. We retain the incidences between pencils. Transferring coefficients along these incidences bounds the joint maximum over $48$ bits. A matching assignment certifies exactness when needed (Section~\ref{subsec:moving-widths}).

\item \emph{Predicting carries.}
Alternating words $1365,2730$ can occur in samples with $42$ agreements. To persist across samples they must predict a carry from a shared pencil. On an event of mass $a$ the error has mass at least $(a^2-\tau^2)/4$, with $\tau=0$ in the continuum and $\tau=1/k$ on the grid. Cutting the offset square at widths that vary with the means turns these constraints into quadratic losses. The largest rounding cost is $275$ units, below the $640$ needed for an extra agreement of each colour.

\item \emph{Independence on odd strides.}
The orange wedge in Figure~\ref{fig:atlas}(a) needs two arguments. The interval and even strides admit half-period translations. For odd $k$, doubling is invertible modulo $k$, so sum and difference residues are independent for a fixed pencil assignment. A quadratic correction excludes the coupling of~\textup{(ii)} without rounding loss (Propositions~\ref{prop:odd-indep} and~\ref{prop:odd-exterior}).

\item \emph{Local rigidity and the price curve.}
Tests on shared difference bits force sufficiently good axes into $X\le1/100$. There, two flows confine the diagonal changes to narrow bands. Packing edits around the four cutoffs costs at most $3/8$ of a queen in lattice rounding. The remaining equality cases reduce to a classification of samples with $42$ agreements and three exceptional families. The exact price curve at the reference axes, a joint flow and moving cuts control both pencils and all minimizing prices (Section~\ref{sec:local}).
\end{enumerate}

Section~\ref{sec:proofs} deduces the main theorems. Section~\ref{sec:verification} describes the division of work between the written proof, the finite certificates and Lean.

\section{Line colourings and duality}\label{sec:prelim}
\subsection{Agreements}\label{subsec:agreements}
\begin{lemma}[Reduction to four-line agreements]\label{lem:completion}
A peaceable placement admits a completion, and each queen is an agreement of its colour in every completion. Conversely, filling all agreements gives a peaceable placement.
\end{lemma}
\begin{proof}
On a line carrying both colours, two successive queens of opposite colours would attack one another. Conversely, opposite agreements cannot share a line. Thus, with cells indexed by $0\le i,j<n$, a white queen requires
$R_i=C_j=S_{i+j}=D_{i-j}=1$, and a black queen requires four zeros. Filling the agreements and trimming the larger army, if necessary, gives
\[ a(n)=\max_{R,C,S,D}\min(W_0,B_0). \]
The formal counting reduction is in \texttt{AllStrideDensity.lean} (\texttt{completion}, \texttt{legal}, \texttt{countBound}).
\end{proof}
\subsection{Haar labels and a supporting price}\label{subsec:haar-duality}
In~\eqref{eq:W-def}--\eqref{eq:B-def} only the labels use the group law. The spatial coordinates $x+y$ and $x-y$ never wrap. Conditional on either axis label, each of $a+b$ and $a-b$ is Haar distributed. This uses translations and inversion alone, even when $G$ has $2$-torsion.

For clarity about measurability, each countable family of line observables factors almost everywhere through a common compact metrizable quotient of $G$. Indeed, approximate each observable in $L^1$ by finite sums of products of interval functions and continuous group functions. For each such group function $f$ take the translation-invariant pseudometric
$\sup_{g\in G}|f(g+a)-f(g+b)|$ on $a,b\in G$. Sum these pseudometrics, truncated at one, with positive summable weights. Quotienting by the kernel gives the desired group, and Haar measure pushes forward to Haar measure. The approximations descend, hence so do their $L^1$ limits. Each line separately has absolutely continuous marginal law with respect to length times Haar measure, so changing versions on null sets has no effect.
\begin{proposition}[Fixed-axis attainment, nested maximizers, and purification]\label{prop:nested}
Fix product-measurable fractional axes $R, C : [0,1]\times G \to [0,1]$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item Binary pencil pairs attain $V_G(p)$ for every $p$. For trivial $G$, $U_{\{0\}}=U_{\mathrm{pur}}(R,C)$.
  \item $V_G$ is convex and $1$-Lipschitz, so the infimum defining $U_G$ is attained.
  \item At some minimizing price $p_*$ two binary maximizers $P_-\le P_+$ admit a mixture with $\EE W=\EE B=U_G$. Here the white line sets are nested up to null sets. The mixture thus has expected score $U_G$ at every price.
\end{enumerate}
\end{proposition}
\begin{proof}
At a cell put $a_1=RC$ and $a_0=(1-R)(1-C)$. A single uniform threshold applied to both pencils gives the expected score pair
\[ \left(\int a_1\min(S,D),\quad\int a_0\min(1-S,1-D)\right). \]
This dominates the fractional scores coordinatewise and averages binary assignments. Thus all three optimizations have the same value at each price. In $L^2$ of the respective line marginals the boxes $0\le S,D\le1$ are weakly compact. Pullback to cells is isometric. Each displayed coordinate is concave and norm-continuous, hence weakly upper semicontinuous. This proves attainment, since almost every threshold of a maximizing pair also maximizes. The supremum of the affine price scores is convex and $1$-Lipschitz since $|W-B|\le1$.

The points in $[0,1]^2$ dominated coordinatewise by a displayed pair form a compact convex set. Let $(b,b)$ be its highest diagonal point. Separate the set from $(b,\infty)^2$. Normalize the nonnegative normal to $(p_*,1-p_*)$. Its support value is $b$, so $U_G=b$.

Choose a threshold mixture giving both scores at least $b$. If the scores differ, mix towards the constant assignment favouring the smaller score until they agree. The smaller score can only increase, so by maximality both now equal $b$. Almost every assignment in this mixture maximizes $H_{p_*}$.

The threshold assignments are nested, and adding either constant assignment preserves nesting. Since $W-B$ averages to zero, we can choose two maximizing assignments from this chain with $W-B$ on opposite sides of zero, allowing one assignment twice in case of equality. Mixing those two to equalize the scores gives the result. This proof also works on the finite grid. The algebra is in \texttt{ThresholdMixture.lean}.
\end{proof}
\subsection{Attainment on the grid and in the continuum}
\begin{proposition}[Exact attainment at every stride $k \ge 1$]\label{prop:attainment}
Every board of side $12k$ admits two peaceable armies of size $21k^2$. In the continuum every Ainley orientation attains $W=B=U_G=7/48$.
\end{proposition}
\begin{proof}
In order $R,C,S,D$, take the masks $(63,455,4095,61688)$. For cell $(i,j)$ read bit $\fl{t/k}$ at $t=i,j,i+j,12k+i-j$, respectively. Fix residues $0\le a,b<k$. The $144$ cells $(ik+a,jk+b)$, $0\le i,j<12$, read diagonal slots $i+j+h$ and $12+i-j-\ell$, where $h=\ind_{a+b\ge k}$ and $\ell=\ind_{a<b}$. Counting these cells gives
\begin{equation}\label{tab:attainment-phases}
\begin{array}{c|rrrr}
(h,\ell)&(0,0)&(0,1)&(1,0)&(1,1)\\ \hline
\text{White}&21&22&20&21\\
\text{Black}&21&20&22&21
\end{array}
\end{equation}
For fixed $b$, the involution $a\mapsto k-1-a$ exchanges $h$ and $\ell$. Paired counts sum to $42$ per colour, including a doubled fixed point when $k$ is odd. Summing gives $21k$ per colour for each $b$, hence $21k^2$ overall. The indices, counts and summation are verified in \texttt{UnrestrictedDensity.lean} and \texttt{AllStrideDensity.lean} (\texttt{referenceLegal}, \texttt{referenceCount}).

The interval involution $a\mapsto1-a$ gives $W=B=21/144$ off null boundaries, independently of the labels. This gives $U_G\ge A$ for all eight orientations. The reverse inequality for these axes follows from the balanced-sample bound of Theorem~\ref{thm:six-contact}\textup{(ii)}, proved independently below.
\end{proof}
\begin{remark}[Two grid conventions]
The reference $(455,63,S^0,D^0)$ of Definition~\ref{def:ainley} gives white counts $22,21,21,20$ in the order of~\eqref{tab:attainment-phases}, with black counts completing each to $42$. Its grid totals are $21k^2+k$ and $21k^2-k$. We use this convention for distances, where only the total density $2A$ matters. For equal armies we use~\eqref{tab:attainment-phases}.
\end{remark}
\section{From a random sample to a finite inequality}\label{sec:machinery}

The same comparison underlies the strips and the central sectors. We sample a square of side twelve and add terms of known expectation to its price score. This leaves a finite optimization for each pair of axis words. The order of averaging matters because conditioning on both words can destroy independence.
\subsection{Sampling and the two carries}\label{subsec:sampling}
Take independent uniform offsets $x,y\in[0,1)$ and independent Haar labels $\alpha,\beta$. Observe the twelve row values $R((i+x)/12,\alpha)$ and column values $C((j+y)/12,\beta)$, $0\le i,j<12$. Use private randomness on each axis to round these to bits with the given conditional means. When the population also matters, take successive differences of the floors of the partial sums with one common uniform shift on that axis. Each difference is a bit of the prescribed mean and the total is rounded to its floor or ceiling. For fractional pencils use an independent uniform threshold per family to preserve both scores.

As in Figure~\ref{fig:sampling}, put $h=\ind_{x+y\ge1}$, $\ell=\ind_{x<y}$ and write $s=x+y-h$, $v'=x-y+\ell$. The $24$ entries of each sampled pencil word are
\[
 S_t=S((t+s)/12,\alpha+\beta),\qquad D_t=D((t-12+v')/12,\alpha-\beta)
 \qquad(0\le t<24).
\]
Cell $(i,j)$ uses $S_{i+j+h}$ and $D_{12+i-j-\ell}$. Let $\widehat W,\widehat B$ count the white and black agreements in the sample. Each cell of the underlying square has the same sampling weight, so $\EE(\widehat W,\widehat B)=144(W,B)$. With tilt $\alpha_p=640(p-1/2)$ the scaled excess satisfies
\begin{equation}\label{eq:tile-score}
 \mathcal H=320(\widehat W+\widehat B-42)+\alpha_p(\widehat W-\widehat B),
 \qquad \EE\mathcal H=92{,}160(H_p-A).
\end{equation}
\par
% Coordinates are (j+y,i+x) in units of one twelfth of the board.
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=3.55mm,y=-3.55mm,font=\footnotesize,>=Stealth]
  \fill[pqBlue!15] (0,0) rectangle (12,12);
  \foreach \i in {0,...,11}{
    \draw[pqInk!28,line width=.22pt] (0,\i+.5)--(12,\i+.5)
          (\i+.75,0)--(\i+.75,12);
    \foreach \j in {0,...,11}
      \fill[pqInk!58] (\j+.75,\i+.5) circle[radius=.071];
  }
  \draw[pqInk,line width=.45pt] (0,0) rectangle (12,12);
  \draw[pqAmber,line width=1pt] (0,11.25)--(11.25,0);
  \draw[pqTeal,line width=.85pt,dash pattern=on 2.4pt off 1pt]
        (4.25,0)--(12,7.75) (0,3.75)--(8.25,12);
  \node[pqAmber,above] at (11.25,0) {$S_{11}$};
  \node[pqTeal,above] at (4.25,0) {$D_7$};
  \node[pqTeal,below right,inner sep=2pt] at (8.25,12) {$D_{15}$};
  \foreach \a/\b/\t in {7.75/3.5/A,3.75/7.5/B}{
    \node[circle,inner sep=0pt,minimum size=11pt,fill=pqInk,draw=white,
          text=white,font=\scriptsize\bfseries] at (\a,\b) {\t};
  }
  \foreach \i in {3,7}{
    \node[left,pqInk] at (0,\i+.5) {$\i$};
    \node[below,pqInk] at (\i+.75,12) {$\i$};
  }
  \node[left,pqInk] at (0,.5) {$i$};
  \node[below,pqInk] at (.75,12) {$j$};
  \begin{scope}[x=1cm,y=-1cm,shift={(5.1,0)}]
    \node[anchor=west,inner sep=0pt] at (0,.35) {Offsets $x=\tfrac12$ and $y=\tfrac34$};
    \node[pqAmber,anchor=west,inner sep=0pt] at (0,1.07)
          {$x+y=1+\tfrac14$};
    \node[pqAmber,anchor=west] at (3,1.07) {$h=1,\quad s=\tfrac14$};
    \node[pqTeal,anchor=west,inner sep=0pt] at (0,1.69)
          {$x-y=-1+\tfrac34$};
    \node[pqTeal,anchor=west] at (3,1.69) {$\ell=1,\quad v'=\tfrac34$};
    \draw[pqInk!75] (0,2.15)--(8.1,2.15) (0,4.20)--(8.1,4.20);
    \draw[pqInk!45,thin] (0,2.85)--(8.1,2.85);
    \node at (.45,2.5) {Cell};
    \node at (1.67,2.5) {$(i,j)$};
    \node at (3.85,2.5) {$S_{i+j+h}$};
    \node at (6.67,2.5) {$D_{12+i-j-\ell}$};
    \foreach \r/\t/\i/\j/\d in {3.21/A/3/7/7,3.84/B/7/3/15}{
      \node[circle,inner sep=0pt,minimum size=11pt,fill=pqInk,
            text=white,font=\scriptsize\bfseries] at (.45,\r) {\t};
      \node at (1.67,\r) {$(\i,\j)$};
      \node[pqAmber] at (3.85,\r) {$S_{\i+\j+1}=S_{11}$};
      \node[pqTeal] at (6.67,\r) {$D_{12+\i-\j-1}=D_{\d}$};
    }
  \end{scope}
\end{tikzpicture}
\caption{Twelve equally spaced rows and columns in the unit square. Cells A and B share $S_{11}$ and use $D_7$ and $D_{15}$, respectively. Both carries are one, so the two indices shift in opposite directions.}
\label{fig:sampling}
\end{figure}\par
On a grid choose independent uniform residues $a,b$ modulo $k$ in $\{0,\ldots,k-1\}$. We use either the raw carries of~\eqref{tab:attainment-phases} or fair ties
\[ h=\ind_{a+b+\zeta\ge k},\qquad \ell=\ind_{a<b+\omega}, \]
with independent fair bits $\zeta,\omega$. Equivalently, choose the offsets independently and uniformly within bins $a,b$ of length $1/k$ and use the interval carries. In both conventions slot $t$ reads lines $kt+a+b-kh$ and $k(t-12)+a-b+k\ell$, extending unused positions consistently. The carries cancel in the actual cell indices, so~\eqref{eq:tile-score} holds unchanged.

Conditional on either axis observation, including its private marks, \emph{each pencil separately} has its original law. Indeed, translating the other offset and label preserves uniform measure. Under fair ties condition on the raw axis before the extra within-bin randomization. Each pencil residue has mass $1/k$ at each interior position and $1/(2k)$ at each endpoint. For a mixture the assertion holds for each fixed assignment. It gives no joint independence of the pencils.
\subsection{Pairing about the actual mean}\label{subsec:chords}
\begin{lemma}[Actual-mean chord decomposition]\label{lem:chord-pairing}
Let $\mu$ be the law of one axis observation $x$, with population $|x|\in\{0,\ldots,12\}$ and actual mean $m=\EE|x|\in[s_*,s_*+1]$ for an integer $s_*$. Restrict $\mu$ to $|x|<m$ and $|x|>m$ to obtain $\mu_-,\mu_+$, and put
\[ M_0=\int(m-|x|)\,d\mu_-=\int(|x|-m)\,d\mu_+ . \]
For $M_0>0$ give a chord $\xi=(x_0,x_1)$ straddling $m$ the measure
\[ d\nu(x_0, x_1) = \frac{|x_1| - |x_0|}{M_0}\, d\mu_-(x_0)\, d\mu_+(x_1), \]
and choose its member $i\in\{0,1\}$ with probabilities
\[ w_0=\frac{|x_1|-m}{|x_1|-|x_0|},\qquad w_1=\frac{m-|x_0|}{|x_1|-|x_0|}. \]
Retain the mass at $|x|=m$ with a dummy partner of weight zero, also when $M_0=0$. The selected member has law $\mu$. With the opposite axis drawn independently and restored to its original law, every linear field $G_\xi$ on a single pencil word with coefficients depending on the chord and global means satisfies
\[ \EE[(m-|x_i|)G_\xi]=0. \]
\end{lemma}
\begin{proof}
Integrating $w_0\,d\nu$ over $x_1$ gives $d\mu_-(x_0)$ by the second formula for $M_0$. Integrating $w_1\,d\nu$ restores $\mu_+$, and observations at the mean keep their full mass. Now average first over the opposite axis. By the preceding marginal property $\EE[G_\xi\mid\xi,i]$ is independent of $i$. The remaining factor has mean $w_0(m-|x_0|)+w_1(m-|x_1|)=0$.
\end{proof}
Thus we may add linear combinations of spins on the two words, where a bit $b$ has spin $2b-1$. Their coefficients may depend on the opposite \emph{mean}, even though the opposite observation has already been integrated out. This permits affine dependence in the opposite strip and exterior panels. In the polar panels of Table~\ref{tab:polar-panels} three sets of coefficients per opposing endpoint are combined over a common denominator. Multiplication by the member weight times its deviation cancels that denominator, leaving degree at most two in each mean. In the opposite-sign sector we pair by black population $12-|x|$ on the axis with surplus white, retaining the physical white bits for scoring.
\subsection{Uniform offsets and carry prediction}\label{subsec:carry-pred}
For a pencil word $P'$ put $\sigma_a(P')=2P'_a-1$ and $\sigma_a^\pm(P')=\sigma_a(P')\pm\sigma_{23-a}(P')$. Write $R_{\mathrm{c}}=1-2h$, $C_{\mathrm{c}}=1-2\ell$. Swapping the two offset-label pairs fixes $S,R_{\mathrm{c}}$ and negates $C_{\mathrm{c}}$. The map $(x,y,\alpha,\beta)\mapsto(1-y,1-x,-\beta,-\alpha)$ fixes $D,C_{\mathrm{c}}$ and negates $R_{\mathrm{c}}$. On the grid flip $\omega$ in the first map, and use $(k-1-b,k-1-a,1-\zeta)$ for $(a,b,\zeta)$ in the second. Hence for coefficients depending only on the means,
\begin{equation}\label{eq:unif-offset-zero}
  \EE\!\left[R_{\mathrm{c}}C_{\mathrm{c}}\!\left(\alpha_0 + \sum_{a=0}^{11}\beta_a\big(\sigma_a^+(S) + \sigma_a^+(D)\big)\right) + \sum_{a=0}^{11}\delta_a\big(C_{\mathrm{c}}\sigma_a^-(S) - R_{\mathrm{c}}\sigma_a^-(D)\big)\right] = 0.
\end{equation}
A second use of symmetry orients the entire equalizing mixture. Put $f(P')=\sigma_6(P')+\sigma_9(P')-\sigma_{14}(P')-\sigma_{17}(P')$ and
\[ F=f(S)+f(D),\qquad J=f(S)-f(D),\qquad L_{\mathrm{sign}}=\sigma_6(D)-\sigma_{17}(D). \]
The two reflections let us choose the signs of $\EE F,\EE J$ independently. Transposition exchanges them and negates $\EE L_{\mathrm{sign}}$. We can therefore arrange that all three expectations are nonnegative. Multiplying by a nonnegative function of a single axis observation preserves this property by the marginal identity. This orientation is chosen once, before the tilt.

Write $\oplus$ for addition modulo two and $\maj$ for majority. Alternating axis words pose a special difficulty because they can turn a pencil bit into a prediction of a carry.
\begin{lemma}[Sharp carry-prediction inequality]\label{lem:carry-pred}
Let $E$ have probability $a$ and depend only on one axis observation, including its private marks and chord choice, before any grid tie breaks. Let $\varepsilon$ be a bit of that observation and $Z$ a binary function of the sum pencil observation, for instance $S_m$ or $\maj(1-S_9,S_{10},S_{13})$. Then
\begin{equation}\label{eq:carry-pred}
  \PP\big(E \text{ and } Z \oplus h \ne\varepsilon\big) \;\ge\; \frac{a^2 - \tau^2}{4},
\end{equation}
where $\tau=0$ on the interval and $\tau=1/k$ on the grid. For $ka$ whole residues the grid bound improves to $\fl{(ka)^2/4}/k^2$. The same bounds hold for $\ell$ and the difference pencil.
\end{lemma}
\begin{proof}
In the continuum, average $Z$ over the Haar sum label at fixed sum residue $s$ to obtain $f(s) \in [0,1]$. Conditional on the column observation at offset $y$, the sum residue $s$ is uniform and $h = \ind_{s < y}$ almost surely, so $g(y) := \PP(Z \oplus h = 1 \mid y) = \int_0^y (1-f(s))\,ds + \int_y^1 f(s)\,ds$ is $1$-Lipschitz with $g(1) = 1 - g(0)$. Extending anti-periodically by $g(y+1) = 1-g(y)$, the intermediate value theorem gives $y_0$ with $g(y_0) = 1/2$, whence $\min(g(y), 1-g(y)) \ge \dist_{\TT}(y, y_0 + 1/2)$. Here $\TT=\RR/\ZZ$. At most $2v$ of the submeasure $E$ lies within distance $v$ of $y_0+1/2$. Integrating $(a - 2v)_+$ over $v \in [0, a/2]$ gives $a^2/4$.

On the grid fix the sum tie bit and index the conditional average by the uniform sum residue. Increasing the column residue by one changes the carry at exactly one summand. The conditional probabilities therefore change by at most $1/k$ and extend by complementation after $k$ steps. Linear interpolation gives the same distance bound. The sum of the distances of $m$ grid points to any centre is at least $\fl{m^2/4}/k$, by taking the nearest points in pairs. Including the grid masses gives $\fl{m^2/4}/k^2$. For a fractional selection, draw a random subset with the prescribed inclusion probabilities, independently of the opposite observation and ties. Use $\EE m^2\ge k^2a^2$ and $\fl{m^2/4}\ge(m^2-1)/4$. Reflecting the column and negating its label converts $\ell$ to the complement of the sum carry (use $1-\omega$ on the grid).
\end{proof}
Take $b_0\in[0,1]$ on the opposite chord. It is independent of $E$, though possibly correlated with the error. By~\eqref{eq:carry-pred}, the correction
\[
  \lambda\!\left(\ind_E \cdot \ind_{Z \oplus h \ne\varepsilon} + \frac{b_0^2}{4} - \frac{\ind_E b_0}{2}\right) \qquad (\lambda \ge 0),
\]
has expectation at least $\frac{\lambda}{4}\big(\EE[(a-b_0)^2]-\tau^2\big)$. We can absorb the entire grid loss in the carry-prediction strip. To see why, suppose $b_0$ equals $b$ with probability $p_0$, zero otherwise. Here $b\ge13/32$ and, away from the already covered boundary $r=8$, $k\ge5$ by $6k\le kr<8k$ and $16\mid kr$. Put $H=b-1/32$. Apply~\eqref{eq:carry-pred} with weight $p_0$ and nonnegativity of the error with weight $1-p_0$. This gives
\[
 \frac{\lambda p_0}{4}\big((a-b)^2-\tau^2\big)
 \;\ge\;-\frac{\lambda p_0 a\tau^2}{4H}.
\]
Indeed $4H[H((a-b)^2-\tau^2)+a\tau^2]=(2H(a-b)+\tau^2)^2+\tau^2(H/8-\tau^2)\ge0$.

By independence $p_0a=\PP(E,b_0=b)$. The rule table selects $E$ on one axis and $b_0=b$ on the other only for row $(31,63)$ against columns $(391,y)$ with $y\in\{455,463,487,903,911,967,399,975\}$. Their spare margins cover this charge for $k\ge600$ by $192$ coefficient checks. Below $600$ we use the signed sector at $(r,c)=(6,2)$ and restrict the margins to grid intervals elsewhere. Just $93$ points require the sharper supporting lines $4k^2\PP(E\text{ and error})\ge4i(ka-i)$ for $i\in\ZZ$, from $\fl{m^2/4}\ge i(m-i)$. The exact checks are in \texttt{strips/finite.py} and the reductions in \texttt{FinitePredictionStrip.lean}.

For the skew band we need a different estimate. Mark rows and columns with probabilities $c,m$ and predict $h$ from the row alone. The error on jointly marked pairs has mass at least $(c+m-1)_+^2/4$. Couple a row at $x$ to a column at $1-x$ ($k-1-a$ on the grid), with independent private marks and labels. Let $u_0,u_1$ be the masses on which both marks hold, split by the prediction. Cross two independent copies of this coupling. When both copies have both marks and the same prediction, the two crossed carries are complementary, in expectation at a grid tie. Twice the error mass is therefore at least $u_0^2+u_1^2\ge(c+m-1)_+^2/2$.
\subsection{The common comparison and its finite checks}\label{subsec:moving-widths}
Fix a target loss $\gamma$ in the units of~\eqref{eq:tile-score}. Write $\mathcal C$ for the sum of the corrections. The basic comparison for two chords of weights $w_i,w'_j$ is
\[
 \EE\mathcal C\ge-b\tau^2,\qquad
 \sum_{i,j=0}^1 w_i w'_j
   \max_{\text{allowed phases and words}}(\mathcal H+\gamma+\mathcal C)_{ij}
 \le0
\]
where the maximum includes the actual phase and pencil words. The first inequality holds after restoring the two marginals. The second bounds the conditional mean given the chords. We also use the weighted and polarized versions below. Averaging yields $92{,}160(H_p-A)\le-\gamma+b\tau^2$. For the equalizing mixture $H_p=U$ at every tilt. For a single assignment we retain both counts, as needed for saturation.

\paragraph{A joint maximum.}
For a cell whose two axes have common colour spin $\varepsilon\in\{-1,1\}$, let $b'=320+\varepsilon\alpha_p$. If $u',v'$ are its two diagonal spins, its reward is
\[
 b'\ind_{u'=v'=\varepsilon}
 =\frac{b'}2+\frac{\varepsilon b'}4(u'+v')-\frac{b'}2\ind_{u'\ne v'} .
\]
For $|t|\le b'/4$ the last term is at most $t(u'-v')$. This transfers $t$ between the two linear coefficients. Collect all coefficients on each physical slot before taking absolute values. Their absolute values plus the constant bound the joint maximum. Feasible transfers can settle a comparison by themselves. A pair of words attaining the bound on the original $144$ cells certifies exactness.

\paragraph{Moving boundaries.}
In the four central sectors, cut each offset axis at $c_\nu,1-c_\nu$, where the widths are linear in the mean deviations. With the lines $x+y=1$ and $x=y$, one width gives $16$ regions (four central triangles, four side rectangles and eight corner triangles), two ordered widths give $36$. On these polygons one can add a function averaging to zero at fixed $x$ or $y$, a spin coefficient averaging to zero at fixed $s$ or $v'$, or a scalar minus its area-weighted average. Sections have piecewise affine endpoints. The conditional identities consequently reduce to polynomial identities on the moving pieces, including one-sided limits at their boundaries.

\paragraph{Interpolation.}
Keep the chord laws fixed. On a triangle the two affine member weights and the interpolated score give a homogeneous cubic in barycentric coordinates $\lambda_i$. Polarization groups terms by multisets of three vertices. The ten coefficients, normalized by permutation multiplicity, have nonnegative weights summing to $(\sum_i\lambda_i)^3=1$. Check each separately, keeping common pencil words in each comparison. A biquadratic on a rectangle gives nine coefficients. Higher degrees use the same Bernstein basis.

On a grid, randomizing within the bins preserves the areas and the axis projections exactly. When $kc_\nu$ is nonintegral the pencil projections require a correction. The checks sum the differences between bin and line weights on boundary cells, identifying slots of the same physical line before taking absolute values. The resulting cost, including prediction errors, is at most $b\tau^2/92{,}160$ in density units, with $b\le275$ in all four sectors.
\subsection{The obstruction and the odd-stride correction}\label{subsec:odd-exterior}
To see why separate marginal conditions can fail, take two independent axis words, each all white with probability $q=55/144$ and all black otherwise. Thus $(z,d)=(68/3,0)$ and $r=c=68/3$. Set both pencils all white on white--white pairs and all black on mixed pairs. On black--black pairs make both all white with probability $q/(1-q)$ and both all black otherwise. Each pencil separately has conditional white probability $q$ given either axis. Yet
\[
 \EE\widehat W=144q^2=\frac{3025}{144}>21,\qquad
 \EE\widehat B=144(1-q)(1-2q)=\frac{1513}{72}>21 .
\]
This is a coupling in the relaxation. The identical nonconstant pencils in this example cannot arise from a fixed assignment on an odd stride, as the following proposition shows.
\begin{proposition}[Odd-stride pencil independence and quadratic charge]\label{prop:odd-indep}
Fix a pencil assignment and an odd stride $k=2t+1$. For independent uniform residues $a,b$ the map
\[ (a,b) \longmapsto (s, d') := (a+b \bmod k,\; a-b \bmod k) \]
is a bijection with inverse $(s,d') \mapsto ((t+1)(s+d'),(t+1)(s-d')) \bmod k$. Thus the two $24$-bit pencil words $S,D$ under the raw carry convention are independent.

Put $P_s := (S_{11}+S_{12})/2$, $P_d := (D_{11}+D_{12})/2$, $m_s := \EE P_s$, $m_d := \EE P_d$, and $\theta := (m_s+m_d)/2$. For any threshold $\beta \in (0,1)$ and nonnegative weights $L, H \ge 0$, the symmetric charge
\begin{equation}\label{eq:polar-charge}
  J(P_s,P_d) := \begin{cases}
    L\{\beta(P_s+P_d) - 2P_sP_d\}, & \text{if } \theta \le \beta,\\
    H(P_s+P_d - 2\beta), & \text{if } \theta \ge \beta,
  \end{cases}
\end{equation}
satisfies $\EE J(P_s,P_d) \ge 0$ (choose either branch at equality, once before sampling chords).
\end{proposition}
\begin{proof}
As $2(t+1)\equiv1\bmod k$, the inverse formula holds. Thus $(s,d')$ is uniform, and $S(s)$ and $D(d')$ are independent. When $\theta\le\beta$, $\EE[P_sP_d]=m_sm_d=\theta^2-(m_s-m_d)^2/4$, so
\[ \EE J(P_s,P_d) = L\big\{2\theta(\beta-\theta) + \tfrac12(m_s-m_d)^2\big\} \ge 0. \]
When $\theta\ge\beta$, $\EE J=2H(\theta-\beta)\ge0$. Word reversal preserves $P_s,P_d$ and exchanging the pencils preserves $J$, so the charge respects both reflections. See \texttt{reindex}, \texttt{independent} and \texttt{gridChoice} in \texttt{PolarAxisPairs.lean}.
\end{proof}
Choose the branch separately for each assignment, before averaging. An external mixture can correlate the words. Both branches will have the same price, so the bound survives mixing.

\section{The mean triangle}\label{sec:atlas}
\subsection{Thirteen regions}\label{subsec:13-sectors}
Take any $s\le U$ for the fixed axes. The exterior $z\ge10$ or $r\ge20$ has area $4458$. The remaining polygon has area $150$ (Figure~\ref{fig:atlas}). Tables~\ref{tab:strict-sectors} and~\ref{tab:central-sectors} give the finite comparisons. Each area counts only points of $\mathcal T$ not assigned in earlier rows.
\begin{table}[!htb]
\centering\small
\caption{Strict losses $s\le A-1/H$. All nine rows apply on the interval and at every stride. Only the exterior row needs a separate argument for odd strides.}
\label{tab:strict-sectors}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrr@{}}
\toprule
Region & Conditions & $H$ & Area \\
\midrule
Exterior & $z \ge 10$ or $r \ge 20$ & $3{,}000{,}000$ & $4458$ \\
Outer strip & $16 \le r \le 20,\; -20 \le c \le 4$ & $1{,}200{,}000$ & $40$ \\
Inner strip & $12 \le r \le 16,\; -16 \le c \le 4$ & $1{,}200{,}000$ & $36$ \\
Opposite strip (Opp.) & $10 \le r \le 12,\; -12 \le c \le 6$ & $1{,}200{,}000$ & $17$ \\
Classified strip (Class.) & $8 \le r \le 10,\; -10 \le c \le 6$ & $1{,}200{,}000$ & $15$ \\
Upper rectangle (UR) & $8 \le z \le 10,\; d \le 6$ & $1{,}200{,}000$ & $9$ \\
Inner rectangle (IR) & $6 \le z \le 8,\; d \le 2$ & $1{,}000{,}000$ & $3$ \\
Skew band (SB) & $5 \le z \le 6,\; d \le 3/2$ & $4{,}000{,}000$ & $3/2$ \\
Carry prediction (CP) & $6 \le r \le 8,\; z \ge 4,\; d \ge 3/2$ & $9{,}216{,}000{,}000$ & $23/8$ \\
\bottomrule
\end{tabular*}
\end{table}
\begin{table}[!htb]
\centering\small
\caption{Central estimates $M^2/512\le92{,}160(A-s)+b\tau^2$. The grid budgets $b$ depend on the line counts.}
\label{tab:central-sectors}
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrr@{}}
\toprule
Region & Conditions & $M$ & $b_{\max}$ & Area \\
\midrule
Wide triangle (W) & $0 \le z \le 5,\; 4d \le z$ & $z$ & $107$ & $25/8$ \\
Signed skew (S) & $0 < z \le 5,\; z/4 \le d \le z/2$ & $z$ & $98$ & $5/2$ \\
Full skew (FS) & $0 < z \le 4,\; z/2 \le d \le z$ & $z$ & $275$ & $4$ \\
Full opposite (FO) & $0 \le z \le d,\; r \le 8$ & $d$ & $246$ & $16$ \\
\bottomrule
\end{tabular*}
\end{table}
In Table~\ref{tab:strict-sectors} the target loss on the scale of~\eqref{eq:tile-score} is $92{,}160/H$. In Table~\ref{tab:central-sectors} the mean loss is $(M/16)^2/2$. The wide triangle includes the edge $d=0$, $0\le z\le5$, with dummy partners of zero weight and $b=0$ at the origin. In FS and FO the respective grid budgets are $135+140\,\ind_{\{j\text{ odd}\}}$ and $135+111\,\ind_{\{j\text{ odd}\}}$, since the two integers in the maximum defining $j$ in Theorem~\ref{thm:exact-12k} have the same parity. For a single assignment the tilt obeys $|\alpha_p|\le35$ in the four central sectors.
\begin{proposition}[Complete coverage and global loss inequality]\label{prop:global-coverage}
The thirteen regions cover the mean triangle $\mathcal T$ of area $4608$, with interior area $150$ and exterior area $4458$. For $\tau=0$ on the interval and $\tau=1/k$ on the board,
\[
 L:=A-s+275\tau^2/92{,}160
 \ \ge\ \min\!\left(\frac{M^2}{47{,}185{,}920},\frac1{9{,}216{,}000{,}000}\right).
\]
In particular, $U_G\le A$. For $r\ge8$ the first seven rows of Table~\ref{tab:strict-sectors} give $s\le A-1/3{,}000{,}000$.
\end{proposition}
\begin{proof}
Outside the exterior row we have $z\le10$ and $r\le20$. For $r\ge8$ use the four strips in decreasing order of $r$. Their lower bounds on $c$ follow from $c\ge-r$. If $r\ge12$ and $c>4$, then $2z=r+c>16$ and $d=z-c<6$, giving UR. If $8\le r\le12$ and $c>6$, then $z>7$. For $z\le8$ this gives $d<2$ (IR), and otherwise $d<4$ (UR).

For $r\le8$ use FO when $z\le d$. For $d<z\le4$ the cuts $d/z=1/4,1/2$ separate W, S and FS. Up to $z=5$, W and S still cover $d\le z/2$. If $4\le z\le5$ and $d>z/2$, then $d>2$ and $r>6$, giving CP. For $5\le z\le6$ use SB up to $d=3/2$ and CP above it, where $r>6.5$. Finally $6\le z\le8$ gives $d\le2$, hence IR. The ordered-field argument is formalized in \texttt{UnrestrictedDensity.lean} (\texttt{globalBound}) and checked by rational polygon clipping in \texttt{unrestricted\_density/atlas.py}.

The strict regions give $L\ge1/9{,}216{,}000{,}000$. Elsewhere use $b\le275$ and $512\cdot92{,}160=47{,}185{,}920$. For the exterior row the parity arguments are given next.
\end{proof}
\subsection{Why the exterior splits by parity}\label{subsec:odd-exterior-atlas}
\paragraph{The part common to all strides.}
The certificate \texttt{exterior} uses a common price depending only on $(r,c)$ and gives $V(p)\le145{,}833/10^6$ on the union
  \[
    z \ge 23 \;\lor\; d \ge 31 \;\lor\; r \ge 32 \;\lor\; (r \ge 20,\, c \le 0) \;\lor\; (20 \le r \le 24,\, c \le 4).
  \]
For $z\ge23$ take $p=1$ and use $36{,}864W\le(96-z)^2-d^2\le5329$. For $d\ge31$ the moment bound in \texttt{axis\_moment\_cover} requires only the separate pencil marginals. If $d<31$ and $r\ge48$, then $c=r-2d\ge-14$, so $36{,}864W\le48\cdot110=5280$. Six panels C, D, F, G, R, O cover the rest of this union ($102$ subdivisions, $2.68\times10^{12}$ chord comparisons and $697.3$ million local maxima).

Add the outer strip and the five zero-charge rows of Table~\ref{tab:polar-panels}. The remaining exterior has area $48.5$ and lies in $[13,23]\times[0,8]$ (\texttt{exteriorCoverage} in \texttt{GpuExteriorExclusion.lean}). It contains the obstruction of Section~\ref{subsec:odd-exterior}.

\paragraph{The interval and even strides.}
The interval and even strides admit half-period translations. The certificate \texttt{gpu\_exterior\_exclusion} uses five $12$-bit tables at $z=13,16,20,22,23$ and skew levels $0,2,4,8$. Ten rectangles pass directly. In the corner $[22,23]\times[0,4]$ with $X<17/20$ we add a contrast term. The tables group endpoints by population, position and shape. Let $I_R,I_C$ indicate chords with endpoint \emph{labels} $(13,33)$ in this grouping. Define $M_R,M_C$ by maximizing over words $w$ with the normalized tag of the selected endpoint and masks $m=63,455$ the quantity
$\big|2|w\cap m|-|w|\big|$, identifying words with their sets of ones. Comparison with the closest reference gives $\EE(M_R+M_C)\ge12(1-X)>9/5$. Independence of chords and $0\le\EE I_R,\EE I_C\le1$ give
\[ \EE\big[I_R M_C+I_C M_R-\tfrac95 I_RI_C\big]\ge0 . \]
For $X\ge17/20$, fifteen $8$-bit moment-separation charts with $90$ controls suffice. The five tables occupy $3.20$~MiB compressed and the corner charts $22$~KiB. The checks use $40$ local blocks without lifts and $51.6$ million chord pairs without bisections or extra comparisons.
\begin{proposition}[Odd-stride exterior exclusion]\label{prop:odd-exterior}
On every $12k\times12k$ board of odd stride with $z\ge10$ or $r\ge20$ there is a price $p$ depending only on the two means such that
\begin{equation}\label{eq:odd-exterior}
  U_n\le V_n(p) \;\le\; \frac{145{,}833}{10^6} \;=\; A - \frac{1}{3{,}000{,}000}.
\end{equation}
\end{proposition}
\begin{proof}
Use the common part above and all nine panels of Table~\ref{tab:polar-panels}. On chords $(0,4095)$ joining the all-black and all-white words, the comparisons use the three sets of coefficients of Section~\ref{subsec:chords}. Panels M and X use~\eqref{eq:polar-charge} at $\beta=3/5$, L and H at $\beta=1/2$. The key point is that L and H share their rectangle and all four corner prices, as do M and X. Their bilinear interpolants thus agree. Fix the price first. For every assignment of both pencils we can then use the branch with nonnegative mean charge, proving the claimed bound on the maximum.

For $r\ge16$ the common part leaves only the following possibilities. If $c\ge16$, use L or H. For $24\le r\le32$ and $0\le c\le16$, use N. For $16\le r\le24$ and $4\le c\le16$, use W up to $c=10$ and M or X thereafter. If $r\le16$, then $z\ge10$ forces $10\le r$ and $20-r\le c\le r$. The successive ranges $[4,6],[6,8],[8,16]$ of $c$ fall in A, B and K. This covers the boundary as well. The coverage argument is formalized in \texttt{PolarAxisPairs.lean} ($85$ declarations), and \texttt{all\_stride\_density/check.py} checks $3{,}147$ faces, including $1{,}073$ requiring the panels.
\end{proof}
The six initial and nine polar panels share a single verifier. Together they use $255$ subdivisions, $9{,}582{,}353{,}938{,}765$ chord comparisons, $86{,}241{,}185{,}448{,}885$ biquadratic coefficients and $2{,}585{,}718{,}252$ exact local maxima.
\begin{table}[ht]
\centering
\caption{The nine polar panels. Each gives $pW+(1-p)B\le A-1/1{,}200{,}000$ in the indicated branch on odd strides. Zero-charge panels also hold on even strides and the interval.}
\label{tab:polar-panels}
\small
\begin{tabular}{@{}ccccll@{}}
\toprule
Panel & $r$ & $c$ & Splits & Branch & Charge in~\eqref{eq:polar-charge} \\
\midrule
\textbf{A} & $[14,16]$ & $[4,6]$ & $5,5$ & all & $0$ \\
\textbf{B} & $[12,16]$ & $[6,8]$ & $5,5$ & all & $0$ \\
\textbf{K} & $[10,16]$ & $[8,16]$ & $5,5$ & all & $0$ \\
\textbf{W} & $[16,24]$ & $[4,10]$ & $4,5$ & all & $0$ \\
\textbf{M} & $[16,24]$ & $[10,16]$ & $4,5$ & $\theta \le 3/5$ & $L = 260$ \\
\textbf{X} & $[16,24]$ & $[10,16]$ & $4,5$ & $\theta \ge 3/5$ & $H = 120$ \\
\textbf{N} & $[24,32]$ & $[0,16]$ & $4,5$ & all & $0$ \\
\textbf{L} & $[16,32]$ & $[16,32]$ & $4,4$ & $\theta \le 1/2$ & $L = 400$ \\
\textbf{H} & $[16,32]$ & $[16,32]$ & $4,4$ & $\theta \ge 1/2$ & $H = 400$ \\
\bottomrule
\end{tabular}
\end{table}
\section{Rigidity and stability near Ainley's pattern}\label{sec:local}
The mean bound takes a near-extremizer close to the origin. To locate its lines, we examine first samples with six white lines on each axis and then arbitrary chords near the origin. This puts the axes within range of a spatial argument at the four cutoffs.
\subsection{Contacts at population six}\label{subsec:six-contact}
\begin{theorem}[Six-contact rigidity]\label{thm:six-contact}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item Every pair of $12$-bit axis words $(R,C)$ with $|R| = |C| = 6$ admits at most $42$ agreements $K = \widehat W + \widehat B$ for any $24$-bit diagonal words $(S,D)$ and any carry phase $(h,\ell)$. Up to reversal and transposition, equality $K = 42$ (\emph{a contact}) occurs only on the six pairs
  \begin{equation}\label{eq:six-contacts}
    (63,231),\; (63,399),\; (63,455),\; (63,483),\; (63,903),\; (175,1365).
  \end{equation}
  \item In the continuum model, if $N_R = N_C = 6$ almost everywhere, then $U_G \le V_G(1/2) \le 7/48 - D_*^2/1152$. For arbitrary measurable axes,
  \[ 288 V_G(1/2) + \frac{D_*^2}{4} \;\le\; 42 + 7(a_R + a_C) + a_R a_C. \]
  \item Among placements on a board of side $12k$, $k\ge2$, admitting a completion with six white rows and six white columns in each residue class modulo $k$, we have $W_0+B_0\le42k^2$. Exactly $32$ labelled placements attain $W_0=B_0=21k^2$, with four occupied sets for each Ainley orientation.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof with the contact enumeration]
Two candidate cells of opposite colours that share a diagonal cannot both be agreements. Among the $36$ white and $36$ black candidates, $31$ disjoint conflicts therefore suffice for $K\le41$. The matching check on $111{,}628$ unordered pairs of the $472$ reversal representatives leaves just~\eqref{eq:six-contacts} with $30$ conflicts. A contact must use every unmatched cell and one endpoint of each conflict. Branching under these constraints gives $672$ agreement sets. The tests below concern bits shared by all samples of the same pencil residue.

Let $\delta$ be the probability of missing a contact, counting other populations as misses. On the interval and for $k\ge2$ we claim
\[ w^2\le4\delta,\qquad w=(D_*-\tau/3)_+ . \]
It is automatic for $\delta\ge1/4$. Otherwise group the contacts by the first five pairs in~\eqref{eq:six-contacts}, the alternating pair, and their transposes, allowing reversals. These four types have disjoint classes on each axis. If their marginal masses are $a_i,b_i$, then $\sum a_i b_i\ge1-\delta$. The largest $a_i$ is at least $1-\delta$, and $a_i b_i+(1-a_i)(1-b_i)\ge1-\delta$ gives $b_i\ge1-\delta$ for this same type. Thus its contacts have mass at least $1-\epsilon$, with $\epsilon=\delta+\delta^2$.

For the alternating type, the contact tests predict the orientation of $175$ from $S$ and predict $h$ from the column orientation and $\maj(1-S_9,S_{10},S_{13})$. Couple columns half a period apart ($\fl{k/2}$ steps on the grid) to the same independent sum observation. The exclusive or of the predictions is fixed by the columns, whereas the carries differ on the interval between their offsets. Thus $2\epsilon\ge\fl{k/2}/k\ge1/3$ on the grid and $2\epsilon\ge1/2$ on the interval, so $4\epsilon\ge1-\tau$. The first prediction and the two-bit distance from $175$ to $63$ give $D_*\le2/3+5\epsilon/6$. Hence $24w\le\min(16+25\delta,8+65\delta)$. Squaring the second bound on $[1/7,1/5]$ and the first on $[1/5,1/4]$ proves the estimate by convexity, since $\delta\ge1/7$.

In the other type, transpose and reflect so that, except on masses $a,b\le\epsilon$, the row belongs to $\{455\}\cup\mathcal U\cup\mathcal V$ and the column is $63$, where $\mathcal U=\{399,903\}$ and $\mathcal V=\{231,483\}$. Indeed the contact tests predict these orientations by $\maj(S_8,S_9,1-S_{14})$ and $S_6$. By marginal independence a correct prediction on mass $1-\epsilon$ forces one orientation to have at least that mass. Write $u_1,v_1$ for the two variant masses. Then $6D_*\le6(a+b)+u_1+v_1$.

Condition on the whole difference observation with residue $t$. Each axis keeps its marginal law, and $\ell=1$ exactly for row offsets below $t$. The triple $(D_8,D_{10},D_{14})=(0,1,0)$ forbids contact for $\ell=1$, but is required for a row in $\mathcal U$ opposite $63$ with $\ell=0$. Hence the conditional miss probability is at least $\min(t,(u_1-b-t)_+)$. The test $(D_9,D_{13},D_{15})=(1,0,1)$ gives the reflected bound with $v_1,1-t$. Their positive supports are disjoint. Integrating the two triangles, or summing their grid values, gives
\[ (u_1-b-\tau)_+^2+(v_1-b-\tau)_+^2\le4\delta . \]
Thus $6w\le14\epsilon+\sqrt{8\delta}\le12\sqrt\delta$.

For populations six, $\EE K+\delta\le42$. For general populations let $i,j$ be their absolute deviations from six. Correcting the row and then the column costs at most $i(6+j)+6j$ agreements, and $i+j$ pays for any miss due to population. The rounding of Section~\ref{subsec:sampling} gives $\EE i=a_R$, $\EE j=a_C$ and $\EE(ij)=a_Ra_C$. Since $\EE K=288H_{1/2}$, this proves \textup{(ii)}.

Under the population hypothesis of \textup{(iii)}, a finite tie forces contact in every sample. At difference residue $1$ the carry $\ell=1$ occurs at row residue $0$, ruling out $\mathcal U$ at every other row residue. Residue $k-1$ similarly confines $\mathcal V$ to the last row residue. They cannot coexist, and double reversal with colour exchange reduces the latter case to the former. For an exceptional residue-zero word let $t$ indicate that it is $399$. The remaining pencil choices give
\[ W_0-B_0\in -4k-2t+\{0,6k+2t\}+\{0,6k-2+2t\}, \]
which excludes zero for $k\ge2$. For canonical axes, intersecting the allowed pencil windows leaves eight boundary positions for $k\ge5$. Exhaustion gives four equal-arm choices, as does direct enumeration for $k=2,3,4$. For $(R,C)=(455,63)$ they can be reconstructed as follows. At each sum residue $s$ and difference residue $d'$ write the full words as $16S'_s+15$ and $16D'_{d'}+2^{20}$. Start with the hexadecimal windows $S'_s=\mathtt{00ff}$ and $D'_{d'}=\mathtt{f0f0}$. Each row below gives one choice of changes.
\[
\begin{array}{c|l}
 \text{Sums}&\text{Differences}\\ \hline
 \text{unchanged}& D'_0=\mathtt{e1e0}\\
 \text{unchanged}& D'_0=\mathtt{e0e0},\ D'_1=\mathtt{f1f0}\\
 S'_{k-1}=\mathtt{007f}& \text{unchanged}\\
 S'_{k-1}=\mathtt{007f}& D'_0=\mathtt{f1f0},\ D'_{k-1}=\mathtt{f070}
\end{array}
\]
Filling the agreements gives four distinct occupied sets per orientation, hence $8\cdot4=32$. The enumeration is external (\texttt{six\_contact\_rigidity}). \texttt{SixContactRigidity.lean} verifies the algebra and discrete triangle sums ($70$ declarations).
\end{proof}
\subsection{From contacts to the local neighbourhood}\label{subsec:central-entry}
\begin{proposition}[Selecting the carry phases]\label{prop:central-entry}
For either model take $s\le\min(A,U)$, $\Delta=A-s$,
$t_0^2=92{,}160 L=92{,}160\Delta+275\tau^2$ and $t^2=t_0^2-135\tau^2$, with nonnegative roots. Then
\begin{equation}\label{eq:central-entry}
 t_0^2<1/100{,}000\quad\Longrightarrow\quad
 M^2/512\le t^2,\qquad 12X+9\tau\le83t+41\tau\le84t_0 .
\end{equation}
Consequently,
\begin{equation}\label{eq:improved-global}
 X^2\le9{,}216{,}000{,}000\, L,\qquad
 P^2\le1{,}327{,}104{,}000{,}000\, L .
\end{equation}
\end{proposition}
\begin{proof}[Proof with the phase comparisons]
Suppose $t_0^2<1/100{,}000$. Proposition~\ref{prop:global-coverage} places us in a central sector with $q=M/16$ and $q^2/2\le t_0^2$. Orient the equalizing mixture as in Section~\ref{subsec:carry-pred}, with reference words $63,455$. Write $q_R,q_C$ for the deficits in mean population from six, counting black on a surplus axis. Thus $q_R+q_C=2q$. On all twelve triangles the largest cut width satisfies $c_*\le2q$, and the barycentric weight $\lambda$ of the origin is at least $1-4q$. If the coefficient $000$ (three copies of the origin) gives an additional average loss $G_0$, then
\[
 q^2/2+\lambda^3G_0\le t_0^2,\qquad \lambda^3\ge0.946 .
\]
Keep the actual chord laws. For populations $6-a,6+b$ on axis $i$, replace only the selection weights $(b+q_i,a-q_i)/(a+b)$ by the \emph{reference weights} $(b,a)/(a+b)$. A chord is \emph{pure} if $b=0$. A member is \emph{central} if its offset belongs to $[c_*,1-c_*]$, including its whole bin on the grid. A chord is \emph{admitted} if all members of positive reference weight are central.

The listed rows are pure $63$ and mixed $(31,127)$. The listed columns are pure $231,399,455,483,903$ and the $25$ mixed types $\{195,199,227,391,451\}\times\{463,487,911,967,975\}$ in increasing white population order. Pure $63,455$ are canonical. We give the three steps of the argument in \texttt{phase\_selection/REPORT.md}, \S\S\,3--6. We add losses only for disjoint events.

\emph{Finding the lists.} On admitted chords an unlisted row against a listed column costs $1/8$. Against an unlisted column failure of the carry requirements of two exceptional families costs $1/10{,}000$. One requires $h\ne\ell$ and the other fails on at least $\min(y,1-y)$ of all rows at column offset $y$. Integrating this last bound on a submeasure of mass $b$ costs at least $b^2/4$. Together these tests first force listed admitted column mass above $1/100$, then bound the mass outside admitted, listed, positive-weight selections by $0.142$ on rows and $0.17$ on columns. All alternating markers are outside these selections. Their mass is thus below half the corresponding prediction parameter, which is at least $1-2q$. The prediction charges are now nonnegative. We may use $t^2$ in place of $t_0^2$ and put $\xi^2=t^2-q^2/2\ge0$.

\emph{Testing both ends.} In this orientation the two tests of the contact argument read
\[
 F_0:(D_{15},D_{13},D_9)=(0,1,0),\qquad
 F_1:(D_{14},D_{10},D_8)=(1,0,1).
\]
For admitted listed chords, success requires $F_\ell$ false. Two classes of variant column members force $F_0$ when $\ell=1$ and $F_1$ when $\ell=0$, respectively. These tests give positive masses $p_R,p_C$ of admitted canonical selections. If $\mu_R,\mu_C$ count all unlisted chords, testing them at \emph{all} offsets against admitted canonical opponents gives
\[
 0.946\big[p_C\mu_R+(p_R-1/2)\mu_C\big]\le8\xi^2 .
\]
The subtraction allows the exceptional column tests to succeed on half the rows. With $p_R\ge0.625$, $p_C\ge0.16$ this gives $\mu_R+\mu_C\le72\xi^2$.

The gain comes from retaining central members even when their partners are near an edge. Against a central listed column, $\ell=1$ on row $31$ costs $5$ in FJ, FM, FK and OJ. Elsewhere the test charges $\ell=0$ on row $127$. A separate difference test charges $1/3$ for failure, giving actual failure mass at most $4\xi^2$. Write $H=2c_*+2\tau$ and put $m_i=q_i+\mu_i$. For mass $u^-$ of the first variant in the lower half the two possible values of $F_0$ give a lower bound
\[
 \tfrac14\big(u^- -3H/2-m_R-m_C^- -\tau\big)_+^2 .
\]
Here $m_C^-$ bounds the missing mass of lower-half columns. This is the area under the positive part of the minimum of two affine functions with slopes $1,-1$ in the difference residue. The analogous $F_1$ bound uses the upper half, except for row $31$ in the same four panels. Their supports are disjoint, so the two areas add. Restoring the wrong halves raises the canonical row and column masses to at least $0.92,0.77$ and reduces the unlisted mass bound to $22\xi^2$.

\emph{Restoring zero-weight members.} On a pure chord of populations $6-a,6$ the first member has actual weight $q_i/a$. At each adjacent coefficient $00j$ the checked loss on admitted canonical pairs is at least the sum, over the two axes, of
\[
 w_0(j)\big(\text{first-member Hamming distance}-\kappa_i a\big)_+/384,
 \qquad (\kappa_R,\kappa_C)=(1,3),
\]
where $w_0(j)$ is the weight at vertex $j$. Conditional on a pure chord the two members are independent by Lemma~\ref{lem:chord-pairing}. Admission and canonicity depend only on the second. Interpolating with weights $3\lambda^2\lambda_j$ thus bounds the total expected excess distance by $128\xi^2/(\lambda^2p_Rp_C)\le210\xi^2$.

Combining the three estimates gives $12X\le a_1q+b_1\xi+32\tau$, with
$(a_1,b_1)=(54.08,23.7)$ in the four indicated panels, $(49.38,26)$ in OH and $(56.14,21.6)$ elsewhere. Each satisfies $2a_1^2+b_1^2\le83^2$. Cauchy--Schwarz twice gives~\eqref{eq:central-entry}, since $83^2+41^2/135<84^2$. Thus $X^2\le49t_0^2=4{,}515{,}840 L$ in this range. Otherwise $X\le1$ suffices, and $P\le12X$ proves~\eqref{eq:improved-global}. The algebra is in \texttt{PhaseSelection.lean}.
\end{proof}
\subsection{The four cutoffs}\label{subsec:ainley-balls}
In this subsection transpose the reference axes to $(63,455)$. The row cutoff is $1/2$ and the column cutoffs are $1/4,1/2,3/4$. Around them take windows of half-widths $1/28,1/16,1/8,1/16$, respectively. Replace each window by a single step of the same white mass and direction. Call this \emph{packing}. Denote the four displacements by $\mathbf w=(h,a,b,c)^{\mathsf T}$, with $c$ local to this calculation. In normalized units set
\[ m=h-b,\qquad J=h+a-b+c,\qquad Z=1+2a-2c . \]
\begin{theorem}[Local bounds in the continuum and on the lattice]\label{thm:ainley-balls}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textup{(Continuum)} For any $G$ and measurable fractional axes with $X\le1/100$, take $p=1/2-J/Z$. Then $|p-1/2|\le50X/49$ and
  \begin{equation}\label{eq:clipped-ball}
    U_G \;\le\; V_G(p) \;\le\; \frac{7}{48} - \frac{X^2}{1500}.
  \end{equation}
  \item \textup{(Lattice)} Put $n=12k$, $T=21k^2$ and $e=nX$, the minimum number of axis edits. If $e=0$, or $e+9\le n/100$, or both $n\ge300{,}000$ and $e\le n/100$, then
  \begin{equation}\label{eq:lattice-ball}
    U_{\mathrm{cnt}} \;\le\; T \qquad\text{and}\qquad U_{\mathrm{cnt}} \;\le\; T + \frac{3}{8} - \frac{e^2}{1500}.
  \end{equation}
  For $k\ge2$ the only placements in this ball with $W_0=B_0=T$ are the $32$ of Theorem~\ref{thm:six-contact}\textup{(iii)}. All have $e=0$.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof with the clipping and lattice certificates]
Write $X=d_n+d_f$ for the edits inside and outside the windows. Then $\|\mathbf w\|_1\le d_n$ and $Z\ge49/50$, giving the price bound. Keep this price fixed. On the lattice use cell centres $(i+1/2,j+1/2)/n$, round the half-widths down in cells and subtract one more cell at the two outer column windows. For $e=0$ use the $42$-agreement bound and attainment. Otherwise the hypotheses give $n\ge1000$, hence $k\ge80$.

\emph{Clipping.}
Write $F=H_p$. For an upper pencil pair $U'$ and a proposed pair $P'$, supermodularity gives
\[ F(P')-F(P'\wedge U')\le F(P'\vee U')-F(U'). \]
Thus it suffices to bound the gain from whitening arbitrary sets of black lines of $U'$. Whitening both lines can gain more than the sum of the separate gains. A flow divides this overlap between the two families. On each triangular piece its section lengths are affine, so capacities at the endpoints control the whole section by interpolation. On a grid of mesh $1/3072$ the two flows use $490$ and $332$ endpoints, with $7{,}251$ and $3{,}495$ nonempty cells, respectively.

At the reference axes and half price the certified loss in $2F$ per unit length is at least $1/98$. For the lattice comparison the continuous input is raised to $1/98+1/50{,}000$ before comparing $2\times2$ boxes on each parity. These margins cover the perturbation of the axes and price. Double reflection with colour exchange gives the lower clips. Between the two stages one restores the outer eighths of the axes, then removes the remaining far edits. The total gain is at least $d_f/5000$ in density, or $e_f\max(1,n/12{,}000)$ in counts for $e_f=nd_f$. The pencils can now be taken to agree with the transposed reference, with free tails chosen accordingly, except on
\[
 |s-1|\le1/24,\qquad |\rho|\le1/16,\qquad
 \big||\rho|-1/3\big|\le1/48
\]
with one extra cell of latitude on the grid.

\emph{Routing.}
Requiring only one pencil test per candidate gives an upper bound additive over lines. Put $v=(-h+2a+b+2c)/6$. Test the sum for white when $y>2/3+v$, for black when $y<1/3+v+e_0$, and the difference otherwise. Choosing $(1-p)e_0=4J(a-c)/(3Z)$ makes the net sum gain zero throughout its band. Integration for the packed steps gives the quadratic loss $Q/24$ up to terms of order $|J|\|\mathbf w\|_1^2$, where $Q=\mathbf w^{\mathsf T}N\mathbf w$ is positive definite and
\[
  N = \begin{pmatrix} 9 & 4 & 1 & 4 \\ 4 & 20 & -12 & 8 \\ 1 & -12 & 13 & -12 \\ 4 & 8 & -12 & 20 \end{pmatrix}, \qquad
  J^2 \le \tfrac32 Q,\quad (a-c)^2 \le \tfrac16 Q,\quad -16Jm \le Q,\quad \|\mathbf w\|_1^2 \le \tfrac{185}{6} Q.
\]

For each packed endpoint $i$ let $\delta_i$ be the deviation from its step and $\kappa_i$ the mass of its positive part, equal to the removed mass. Its moment $M_i=\int|x-i||\delta_i|$ (including the label integral) is at least $\kappa_i^2$ by filling nearest the endpoint on each side. Write $\mathcal M=\sum M_i$. The linear loss is at least $24\mathcal M/49$.

The middle difference band requires both edits at $1/2$. Extend the decreasing row and increasing column steps to the line, keeping their edits. At fixed difference $\rho$ and label $\gamma$ the white and black overlap lengths differ by $m-\rho$, because the edits have zero integral. Relative to $(m-\rho)_+$ and $(\rho-m)_+$ they therefore have the same nonnegative excess $E(\rho,\gamma)$. Its full integral is the sum of the two middle moments. Indeed the product of the two edits integrates to zero and the linear terms integrate against affine lengths of slopes $1$ and $-1$. Restricting to $|\rho|\le1/16$ only decreases this integral. For integer endpoints the excess is affine between successive integers, so the integer sum has the same bound.

The remaining outer difference and product terms in the clipping estimates leave a loss of at least $Q/40+\mathcal M/16$. Since
\[
 d_n\le\sqrt{185Q/6}+4\sqrt{\mathcal M},\qquad
 d_n^2\le(40\cdot185/6+256)(Q/40+\mathcal M/16),
\]
the coefficient is below $1500$. The far gain covers $X^2-d_n^2\le d_f/50$, proving~\eqref{eq:clipped-ball}.

\emph{Rounding and equality.}
Measure lengths now in cells, so $Q,\mathcal M$ scale by $n^2$. A positive slope jump $b'$ at fractional position $\theta$ in a unit interval contributes trapezoidal excess $b'\theta(1-\theta)/2\le b'/8$. Only six such off-grid jumps are possible, one of each weight $p,1-p$ at the sum ends, the difference ends and the difference switches. Thus the excess is at most $3(p+(1-p))/8=3/8$. Hence
\[ n^2 V_n(p)\le T+3/8-Q/40-\mathcal M/16-e_f\max(1,n/12{,}000). \]
This gives the distance bound in~\eqref{eq:lattice-ball}. If $U_{\mathrm{cnt}}\ge T$, then $e_f=0$, $Q\le15$ and $\mathcal M\le6$. Hence $\|\mathbf w\|_1<22$ and every irregular edit lies within six cells of its packed endpoint. As $n/4+22+12<n/3-n/48-1$, products involving either outer window cannot reach the outer difference bands. Dropping those costs improves the moment loss to $21\mathcal M/49$, greater than $3/8$ for positive integral $\mathcal M$. Thus the axes are packed.

There remain $43$ integer vectors, $22$ up to reflection. Polynomial evaluation for $k\ge80$ excludes $16$ representatives by checking forward differences at $80$. The origin and slides $(0,-1,-1,0),(0,0,-1,-1)$ attain $U_{\mathrm{cnt}}=T$. Each slide changes two columns of opposite colours in the same residue class. All populations remain six, so Theorem~\ref{thm:six-contact} excludes both slides from actual ties. On the last three rays
$(-1,0,1,1)$, $(-1,1,2,1)$, $(-2,2,4,2)$, monotone sum prefixes and Fourier--Motzkin elimination give strict loss for all $k\ge80$. These are the external checks in \texttt{packed.py} and \texttt{prefix.py}. The algebraic reductions are in \texttt{ClippedAinleyBall.lean} ($39$ declarations) and \texttt{LatticeAinleyBall.lean} ($60$).
\end{proof}
\subsection{From the axes to the pencils and the price}\label{subsec:four-family}
A joint flow works for arbitrary axes. Near the reference pair we can do better by computing the price curve and locating the lines on which a maximizing pencil can change.
\begin{theorem}[Joint pencil flow]\label{thm:joint-flow}
Fix any Ainley orientation and let $X,Y$ here be the distances to that orientation. For arbitrary axes and any diagonal assignment or mixture, on the interval with compact abelian $G$ or on a $12k$ board, put $\Delta=A-\min(W,B)$. Let $W',B'$ be the scores of the same pencils on the reference axes and $\eta=2A-W'-B'\ge0$. Then
\begin{equation}\label{eq:joint-flow}
  (Y - 4\tau)_+^2 \;\le\; 254\eta + 56\tau^2, \qquad \eta \;\le\; 2\Delta + XY + \frac{X^2}{4}, \qquad X + Y \;\le\; 23\sqrt{\Delta_+} + 256X + 12\tau.
\end{equation}
\end{theorem}
\begin{proof}[Proof with the joint flow certificate]
Theorem~\ref{thm:six-contact}\textup{(i)} gives $\eta\ge0$. On the reference axes let $e,f$ mark the two pencil errors at a candidate cell. At a reference agreement the loss is $e\lor f$, so $256$ times the loss dominates $te+(256-t)f$ for any $0\le t\le256$. When both reference bits are wrong the loss is $-ef$ and we can negate the same linear bound. When just one is wrong, any gain requires a change of that bit. Thus the cell losses bound a sum of individual error indicators with signed coefficients.

The certificate chooses integer transfers $t$ on $48$ triangles in the joint residue square $(s,v')$, with two inverse carry phases per triangle. Bisect each constant run of the reference pencils on the tested domains, taking sums first. At a point of half $i$ let $D'$ be the distance in slots to the nearer endpoint of the original run. The mean coefficient $g$ of its error, conditional on its own residue, satisfies $4g\ge P_iD'$, where
\[ (P_i)=(39,78,78,39,468,312,117,104,104,117,312,468). \]
This follows by checking endpoints of affine sections. An error of length $E_i$ has least first moment when placed next to the endpoint. Hence $\sum_i P_iE_i^2\le2048\eta$ and $Y^2\le2048(29/234)\eta=(29{,}696/117)\eta$ by Cauchy--Schwarz, since $\sum_i1/P_i=29/234$. On the grid the shift $(5\varepsilon,2\varepsilon)$ breaks ties only in choosing transfers. Periodicity reduces the rounding check to $k\le255$ ($5{,}559{,}680$ residue pairs in \texttt{direct.cpp}), giving the first bound in~\eqref{eq:joint-flow}.

The section checks show that with reference pencils on the tested slots and arbitrary bits elsewhere, flipping one axis line cannot improve total agreement, even at grid endpoints. Changing pencils increases this gain by at most $Y$, since each crossing pencil line is used once at most. Expanding in the two axis changes thus costs at most $XY$ in linear terms. The product costs at most the product of the two axis distances, hence $X^2/4$. This gives the second inequality, and completing the square gives the third. The algebra is verified in \texttt{JointPencilFlow.lean} ($58$ declarations).
\end{proof}
\begin{theorem}[Exact canonical price curve]\label{thm:canonical-price}
At fixed canonical Ainley axes, for every compact abelian group $G$ and price $u\in[0,1]$, set $p=\max(u,1-u)$ and $q=1-p$. Then $V(u)=\sup_{S,D}\{uW+(1-u)B\}$ is given by
\begin{equation}\label{eq:canonical-V}
  V(u) = \begin{cases}
    \dfrac{7}{48} + \dfrac{(2p-1)^2(7-3p)}{48pq}, & \dfrac{1}{2} \le p \le \dfrac{5}{9},\\[8pt]
    \dfrac{p}{4} + \dfrac{q}{64p}, & \dfrac{5}{9} \le p \le 1.
  \end{cases}
\end{equation}
In particular, $V(u) \ge A + \frac{16}{9}(p - \frac12)^2$ for $p \le 5/9$, and $u = 1/2$ is the unique minimizer. For $n=12k$, $k\ge1$, the sharp uniform grid bound is
\begin{equation}\label{eq:canonical-grid-err}
  0 \;\le\; n^2\big(V_n(u) - V(u)\big) \;\le\; \frac{17}{36}.
\end{equation}
\end{theorem}
\begin{proof}[Proof with the grid calculation]
The axes ignore labels. Thresholding the two marginal white probabilities at a common uniform level can only improve both expected scores. Thus spatial pencils suffice. By double reflection and colour exchange take price $p\ge1/2$. The reference pair $P_0$ maximizes at half price. For any pair $P'$, supermodularity and monotonicity of $W-B$ give
\[ H_p(P'\vee P_0)-H_p(P')\ge H_{1/2}(P_0)-H_{1/2}(P'\wedge P_0)\ge0 . \]
Above $P_0$, on $s=1+v$ with $0<v<1/4$, eligible white differences lie in $[v,1/2-v]$ while eligible black differences have $-\rho\in[1/3,1/2+v]$. The first set shrinks and the second grows. Thus whitening a sum has nonincreasing gain, and we can take the prefix $s<1+t$, $0\le t\le1/4$.

Optimize each difference by comparing its weighted white and black lengths. Writing $a=p-1/2$, the resulting white set can be taken as $[-l,m]\cup[R',3/4]$ with $l=(p+qt)/(1+p)$. Cut the candidate rectangles at $2x-\rho=1+t$ and integrate. The optimized score $F(t)$ has derivative
\[
\begin{array}{c|ccc}
 &m&R'&F'(t)\\ \hline
 t\le1/4-a/p&t+a/p&(q-pt)/(1+q)&(2p-1-3pqt)/(2+pq)\\
 t\ge1/4-a/p&1/4&1/4&(3p-1-8pt)/(4(1+p)).
\end{array}
\]
The derivatives agree at the join and decrease strictly on the active pieces. The maximizer $t_*$ is $(2p-1)/(3pq)$ up to $p=5/9$ and $(3p-1)/(8p)$ thereafter. Substitution gives~\eqref{eq:canonical-V}.

For the grid lower bound, sample the continuum optimizer using one pair of independent uniform within-cell shifts shared by all cells. For the upper bound apply the prefix argument separately to each parity of $n\rho$. At most four integer thresholds $T'$ of that parity with $|T'-nt_*|<4$ need testing. The variance estimate for the three off-grid knots gives~\eqref{eq:canonical-grid-err}. A Chinese remainder construction approaches $17/36$ on each parity of $k$. See \texttt{ainley\_support/REPORT.md}, \S\S\,3--5, for both arguments, \texttt{AinleySupport.lean} for the algebra and \texttt{direct.cpp} for independent finite checks.
\end{proof}
\begin{theorem}[Localization of prices and individual maximizers]\label{thm:price-support}
Return to arbitrary axes and their own $V,U$. Put $\sigma = 0$ on the interval and $\sigma = 1/(12k) = \tau/12$ on a $12k$ board. Assume $X \le 1/1000$ and $\sigma \le 1/4800$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item For any price $p \in [0,1]$ with $V(p) \le U + \epsilon$ ($0 \le \epsilon \le 10^{-6}$),
  \begin{equation}\label{eq:opt-price}
    \left|p - \frac{1}{2}\right| \;\le\; \frac{14}{3}X + \frac{21}{10}\sigma + \frac{3}{4}\sqrt{\epsilon},
  \end{equation}
  and \emph{every} diagonal pair attaining $V(p)$ satisfies
  \begin{equation}\label{eq:opt-support}
    Y \;\le\; 188X + 153\sigma + 25\sqrt{\epsilon}.
  \end{equation}
  \item If both agreement scores (or their expectations in a mixture) are at least $s_0$, set $L_0 := A - s_0 + 3\sigma^2/8$. Whenever $0 \le L_0 \le 10^{-6}$,
  \begin{equation}\label{eq:sharp-four-family}
    X + Y \;\le\; 2608\sqrt{L_0} + 84\sigma.
  \end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}[Proof with the moving-cut estimates]
For $0\le t\le1/192$ take the upper pencils white except on
\[
 S:\ [1+11t,2-23t],\qquad
 D:\ [-3/4+2t,-1/3-5t]\cup[19t,1/3-5t].
\]
The six endpoints move inwards at speeds summing to $65$. At $t=1/192$ the first clipping flow gives a loss of at least $1/196-3\sigma$ per unit length under simultaneous whitening at the reference axes and half price. Before that cut, the gain on a line entering at time $t>0$ is at most $-t+5\sigma/11$. This is an affine intersection calculation in the continuum. The grid check uses $910$ ray starts for $k\ge80$.

Let $X_+,X_-$ be the total additions and removals of white on the axes and put
\[
 \lambda_\pm=\tfrac12\big(\pm(p-1/2)\big)_++\max(p,1-p)X_\pm,
 \qquad H=1/196-\max(\lambda_+,\lambda_-)-3\sigma .
\]
A line meets like-coloured reference axes on length at most $1/2$. The two terms of $\lambda_\pm$ therefore cover the change of price and of axes, using reflection for removals. Order the excess lines by entry time. At each addition the opposite pencil lies below the simultaneous upper pair, so supermodularity bounds its gain. For $0\le z\le H$, lines entering by time $\lambda_\pm+5\sigma/11+z$ on their respective sides have total length at most $65(\lambda_++\lambda_-)+84\sigma+130z$, including the grid endpoints. Each later error costs at least $z$ per unit length. Integrating the mass of later errors up to $0<h\le H$ and writing $v=V(p)-H_p$ yields
\[ Y\le65(\lambda_++\lambda_-)+84\sigma+65h+v/h . \]

For the price estimate use symmetry to put $p=1/2+a$, $a\ge0$. Let $B_*$ be the half-price score at the actual axes of the reference pencils, averaged over uniform shifts on the grid and keeping a half-price maximizer's exterior difference bits. Interpolate the axes linearly from the reference, keeping these exterior bits fixed. At parameter $r$ the support estimate with $v=0$ bounds each signed error by $65rX_\pm/2+42\sigma$. Integrating the resulting gain against $X_\pm/2$ gives the first inequality below. For the second, the optimizer of~\eqref{eq:canonical-V} adds white length $a(3-p)/(p(1-p))$ for $0\le a\le1/18$, with the same mean length on the grid. The change of axes costs at most $13aX/2$, including the change of baseline price. Thus
\[
 V(1/2)\le B_*+65X^2/8+21X\sigma,\qquad
 V(p)\ge B_*+16a^2/9-13aX/2 .
\]
Using $V(p)\le V(1/2)+\epsilon$ and solving the quadratic gives~\eqref{eq:opt-price}. Its right side is below $1/18$, so convexity excludes larger $a$. Now $H>0$ and taking $h\downarrow0$ for $v=0$ gives~\eqref{eq:opt-support}.

At the local price $1/2-J/Z$ of Theorem~\ref{thm:ainley-balls} we have $v\le L_0-X^2/1500$, $\lambda_++\lambda_-\le50X/49$ and $H>1/1000$. Taking $h=\sqrt{v/65}$, with a limit at zero, gives
\[
 X+Y\le(1+65\cdot50/49)X+2\sqrt{65v}+84\sigma
 \le2608\sqrt{L_0}+84\sigma
\]
by Cauchy--Schwarz. The algebra is in \texttt{OptimalPriceStability.lean} ($39$ declarations).
\end{proof}
\section{Proofs of the main theorems}\label{sec:proofs}
\subsection{Counting and saturation}\label{subsec:proof-thm1}
\begin{proof}[Proof of Theorem~\ref{thm:exact-12k}]
Put $T=21k^2$. Proposition~\ref{prop:attainment} gives the lower bound. Fix a placement with at least $T$ queens of each colour and take any consistent completion. Then $W_0,B_0\ge T$, excluding all nine strict regions. Apply the central comparison to this assignment, orienting it before choosing the tilt. Since $j=kM/8$, multiplying by $k^2$ gives
\begin{equation}\label{eq:int-count-gap}
 (320+\alpha_p)(W_0-T)+(320-\alpha_p)(B_0-T)+j^2/8\le b\le275 .
\end{equation}
Both coefficients are at least $285$. Thus both integer excesses vanish. This proves~\eqref{eq:exact-12k} and every agreement is occupied. A vacant cell missing an attack by one colour could be made an agreement of the other by completing its empty lines accordingly. This proves saturation.

For arbitrary $n$, embed the construction of stride $\fl{n/12}$, using the empty board if $n<12$. Conversely pad to side $12\ce{n/12}$. If $12\nmid n$, only the main diagonal through the new cell $(n,n)$ meets the old board. This cell cannot be attacked by both colours, so saturation saves one queen in the upper bound. This proves~\eqref{eq:all-n-sandwich}. Since padding or trimming costs at most eleven lines per axis, $7(n-11)_+^2\le48a(n)\le7(n+11)^2$, proving the limit.

We have $16\max(|R_0-6k|,|C_0-6k|)=kr<8k$, so both colours receive more than $11k/2$ lines of each axis. Completing all empty lines against either colour proves the occupancy claim. From $j^2\le8b$ we have $j\le45$. Even $j$ gives $b\le135$ and hence $j\le32$. The counting, saturation and padding deductions are in \texttt{AllStrideDensity.lean}.

\emph{Vacant lines.} Suppose $k\ge240$. Put $N=|12k-R_0-C_0|$ and $J=|R_0-C_0|$. We show first that no prediction allowance is needed at equality. A charge, scaled by $k^2$, is $270e+\alpha p_0(f^2-2fm)$, where $m$ is the marked mass times $k$, $e$ the error mass times $k^2$ and $0\le p_0\le1$. By Lemma~\ref{lem:carry-pred}, $4e\ge m^2-1$. For $\alpha\le60$ this suffices since $f\ge k-j\ge6$ (split at $m=3$). For $\alpha\le135/2$ a negative charge requires $f<m+1$. With $a$ alternating words among the $k$ residues of this axis, either $m=a$, $f\ge k-j$, or $m\le(2a+k)/3$, $f\ge k-3j/4$. Hence $a>k-9j/8-3/2$.

The panels needing this last test are FN and the four FO panels. Here $kc_*$ is integral and at most $j$. An alternating word has population six. Discarding at most $2j/k$ in the outer bins, the mass of pure chords with a central alternating member is at least $1-(25j+12)/(8k)$. Against an admitted opponent its loss at $000$ is at least $1/8$. Against arbitrary mixed opponents of populations other than $(5,7)$ the additional edge check gives $1/14$. Among all draws the nonadmitted pure and $(5,7)$ chords have mass at most $4j/(k-j)$, since each positive reference member has actual weight at least $(k-j)/(2k)$. With $\lambda\ge1-2j/k$ we would obtain
\[
 275\ge\frac{j^2}{8}+\frac{k^2}{14}
 (1-2j/k)^3\left(1-\frac{25j+12}{8k}\right)\left(1-\frac{4j}{k-j}\right).
\]
The right side increases with $k$ and exceeds $275$ at $240$ for each $0\le j\le45$.

The remaining budgets in W and S are $107v(8-v)/16$, $v=5N\bmod8$, and $(0,98,34,98)$ indexed by $N\bmod4$. In FS the budget is $140\ind_{\{N\text{ odd}\}}$ and in FO at most $(68+86J/k)\ind_{\{J\text{ odd}\}}$. On shared boundaries every applicable estimate holds. The largest budget is $140$, so $j\le33$.

With a vacant row or column, a nonzero multiple of four for $N$ would require $4J<N$ and $N\equiv4\bmod8$. Recolour one vacant line with probability $4/5$. The new means have $N'=N\pm4/5$, $4J'\le4J+16/5\le N'$ and $5N'/8$ integral. This aligns the W cut exactly, giving zero budget despite $N'>0$. Every occupied agreement survives either choice. Pair about the new mean to restore the fractional axis law. The $\alpha\le60$ argument applies to fractional marks. Similarly a step of the signed total from $\pm2$ towards zero requires $J=0$ at that endpoint. Recolouring with probability $2/5$ gives $N'=8/5$, $J'=2/5$ and the same contradiction. Three vacant lines would give four consecutive signed totals $12k-R_0-C_0$, containing either a nonzero multiple of four or such a step. See \texttt{AlternatingAxisGap.lean} and \texttt{phase\_selection/vacancies.py}.

\emph{Classification.} Let $k\ge8{,}600$. If $U_n\ge A$, take $s=A$. Then $t_0^2=275/k^2<1/100{,}000$, so Proposition~\ref{prop:central-entry} gives
\[
 e+9=12kX+9\le83\sqrt{140}+41\le12k/100 .
\]
Theorem~\ref{thm:ainley-balls}\textup{(ii)} gives $U_n\le A$ for every axis pair at these strides. For an actual tie it also forces canonical axes and leaves exactly $32$ labelled placements.
\end{proof}
\subsection{Stability in both models}\label{subsec:proof-thm23}
\begin{proof}[Proof of Theorems~\ref{thm:continuum-unique}, \ref{thm:continuum-stability} and \ref{thm:finite-stability}\textup{(i)}]
Take $s$ as in the theorems. On the interval $s\le U_G\le A$ by Proposition~\ref{prop:global-coverage}, and on the grid $s\le A$ by the count. With $\Delta=A-s$ and $L=\Delta+275\tau^2/92{,}160$, combine that proposition with~\eqref{eq:improved-global} to obtain~\eqref{eq:global-continuum} and~\eqref{eq:global-finite}.

In the local range $t_0=\sqrt{92{,}160L}\le1/700$. By~\eqref{eq:central-entry}, $12X+9\tau\le84/700=12/100$. Thus the closest orientation is unique by separation and on a grid $e+9\le n/100$.

Set $\sigma=\tau/12\le1/4800$. Theorem~\ref{thm:ainley-balls} gives
\[
 X^2\le1500 L_0,\qquad L_0=\Delta+3\sigma^2/8
 =\Delta+240\tau^2/92{,}160\le L .
\]
In particular $X\le1/5000$ and $L_0\le10^{-6}$. When $s=U_G$ use an equalizing mixture. Otherwise the given scores already dominate $s$. Theorem~\ref{thm:price-support}\textup{(ii)} gives $X+Y\le2608\sqrt L+84\sigma$, proving~\eqref{eq:ball-stability} and~\eqref{eq:local-finite}. For every minimizing price and each of its maximizers use part~\textup{(i)} with $\epsilon=0$ and $\sqrt{1500}\le155/4$. Then
\[
 |p-1/2|\le\tfrac{1085}{6}\sqrt L+\tfrac{21}{10}\sigma
 \le181\sqrt L+7\tau/40,\qquad
 Y\le7285\sqrt L+153\sigma=7285\sqrt L+51\tau/4 .
\]
This includes~\eqref{eq:price-support-loc}. At continuum equality we have $X=Y=0$ and $p=1/2$, with the same conclusion for every maximizer on the tested domains. Conversely, Proposition~\ref{prop:attainment} realizes equality in each orientation. Proposition~\ref{prop:nested} identifies the purified value. The algebraic deductions are in \texttt{UnrestrictedDensity.lean} ($24$ declarations).
\end{proof}
\subsection{The occupied sets on arbitrary boards}\label{subsec:proof-thm4}
\begin{proof}[Proof of Theorem~\ref{thm:finite-stability}\textup{(ii)}]
On a board of side $12k$ let $E$ be the three-state disagreement with the raw reference in a closest orientation. Changing one line affects at most $1/(12k)$ of the area. An untested difference has no reference candidate. Thus the mass occupied outside the corresponding reference colour is at most $X+Y$. The raw reference has mass $2A$ and the actual placement at least $2(A-\Delta)$, with $s$ the smaller army fraction. The missing mass is therefore at most $2\Delta+X+Y$. Counting a colour change twice gives
\begin{equation}\label{eq:hamming-12k}
  E \;\le\; 2\Delta + 2(X + Y).
\end{equation}

Pad to $N=12\ce{n/12}=12k$ and put $w=N-n\le11$. The added area is $1-(n/N)^2\le2w/N$. Hence
\[
 L\le \delta+A\big(1-n^2/N^2\big)+\frac{55}{128N^2}
 =s_0^2\le\delta+\frac4n ,
\]
since $22A+55/128<4$. In the local range, part~\textup{(i)} and~\eqref{eq:hamming-12k} now bound the padded disagreement by $2s_0^2+5216s_0+168/N$.

Restriction to the old square increases the fraction by at most $1-(n/N)^2\le2w/N$. In the chosen orientation suppose the retained rows start at index $a$, $0\le a\le w$. For $i/n\le x<(i+1)/n$,
\[ -\frac{a}{N} \;\le\; x - \frac{a+i}{N} \;\le\; \frac{w+1-a}{N}. \]
The displacement lies in a fixed interval of length $(w+1)/N$ containing zero, and similarly for columns. For sums and differences the length doubles. A discrepancy with the continuous pattern requires crossing one of four axis thresholds, one sum threshold or four difference thresholds, taking omitted difference slots black. Each coordinate has density at most one. Hence the additional area is at most $(4+2+8)(w+1)/N$, giving
\[ E_n \;\le\; 2s_0^2 + 5216 s_0 + \frac{168 + 2w + 14(w+1)}{N} \;\le\; 2s_0^2 + 5216 s_0 + \frac{358}{N}, \]
since $168+16\cdot11+14=358$. If $213{,}000s_0\le1$, then $45{,}158{,}400{,}000s_0^2\le1$ and $1/N\le2s_0$. Substitution gives~\eqref{eq:En-global}. Otherwise $E_n\le1$ suffices.
\end{proof}
\section{Computer-assisted verification}\label{sec:verification}
\paragraph{Scope.}
The manuscript and the reports in \texttt{code/} supply the measure theory, restoration of marginals, geometry of moving cuts and the correspondence between the inequalities and the algorithms. The guide \texttt{code/DEPENDENCY\_MAP.md} links each step to its proof and verifier.

Lean~4.37.0 checks the algebraic reductions, including the deductions of counting, saturation and padding from the comparison bounds. The four central sectors share one proof in \texttt{Sectors.lean}. The $18$ standalone files contain $964$ top-level declarations and use only Lean core. Each file is checked without warnings, with axiom dependencies restricted to \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The finite comparisons are external to Lean. One C++17 verifier handles all twelve triangles. Its $461$-line price reader is in \texttt{common/sector/tables.hpp}. The strip and rectangle verifiers also share code across panels. We use integer arithmetic with fatal undefined-behaviour checks. The central scans cover $190{,}166{,}956{,}075{,}200$ chord pairs across the twelve triangles. Independent Python routines use exact directed cuts to check selected maxima and resolve all $313{,}764$ region comparisons referred by the scans. Floating-point optimization served only to find candidate prices.

\paragraph{Reproduction.}
\url{https://github.com/jasondavies/peaceable-queens-density}

\noindent For a full replay, unpack \texttt{peaceable-queens-density-prices.tar} at the repository root.
The SHA-256 manifest covers $468$ files totalling $452.6$~MiB. The twelve central tables occupy $339.4$~MiB compressed. We removed redundant prices, rounded others and restored precision selectively, then repeated every comparison. The archive stores integer differences from templates. The decoder in \texttt{sectors/prices.py} checks the SHA-256 digest of each expanded table.

Run \texttt{python3 -B code/verify.py fast} for the inventory, Lean proofs, exact samples and negative tests. Replace \texttt{fast} by \texttt{samples} if the twelve full tables are absent, or by \texttt{verify} to repeat the exhaustive scans. All checks default to one thread.
\newpage
\subsection{Questions}\label{subsec:open}
What is the least $k_0$ such that the $32$ placements exhaust the optima for all $k\ge k_0$? Additional optima occur at $k=1$, while Theorem~\ref{thm:exact-12k} gives $k_0\le8{,}600$.

Away from multiples of twelve, how does the error in approximating $a(n)$ by $7n^2/48$ depend on parity? Can the extremizers be classified? The shortfall at $49$~\cite{Davies2026Shortfall} illustrates the obstruction to simple rounding.

Does the prescribed rook price already satisfy $V_G(p_0)\le7/48$ whenever defined? Can one replace the twelve central tables by a shorter argument?

\section*{Acknowledgements}
We thank the contributors to OEIS~A250000, in particular R.~Pratt and P.~Tabatabai, for the computational record~\cite{OEIS_A250000}. We gratefully acknowledge the work of S.~Ainley and B.~Jubin on the construction, R.~A.~Bosch on its integer-programming formulation, and K.~Clinch, M.~Drescher, T.~Huynh, A.~Saffidine and J.~P.~Harries on bounds and toroidal boards.
\section*{Declaration of AI use}
The author initiated and directed this research. GPT-6.3-Astra (OpenAI), used through Codex, contributed to the mathematical arguments, the design and implementation of the certificates and their verifiers, the Lean formalization, and the drafting and revision of this paper. Section~\ref{sec:verification} distinguishes the arguments checked by Lean, the external computations and the mathematical steps that require review by the reader.

\end{document}